\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage{caption}
\usepackage[authoryear,round]{natbib}
\usepackage{xcolor,tikz}
\usepackage{algorithm,algpseudocode}
\algrenewcommand\algorithmicrequire{\textbf{Input:}}
\algrenewcommand\algorithmicensure{\textbf{Output:}}
\usetikzlibrary{shapes.geometric}
\usepackage[colorlinks,allcolors=ink]{hyperref}

\definecolor{ink}{HTML}{164D69}
\definecolor{cA}{HTML}{1F6F9C}
\definecolor{cB}{HTML}{D9622B}
\definecolor{cC}{HTML}{2F9E6E}
\definecolor{cD}{HTML}{A0307A}
\newcommand{\markA}{\node[circle,fill=cA,draw=white,line width=.3pt,inner sep=0pt,minimum size=4pt]}
\newcommand{\markB}{\node[rectangle,fill=cB,draw=white,line width=.3pt,inner sep=0pt,minimum size=3.6pt]}
\newcommand{\markC}{\node[diamond,fill=cC,draw=white,line width=.3pt,inner sep=0pt,minimum size=5.4pt]}
\newcommand{\markD}{\node[regular polygon,regular polygon sides=3,fill=cD,draw=white,line width=.3pt,inner sep=0pt,minimum size=5.4pt]}
\newtheorem{thm}{Theorem}
\newtheorem{lem}{Lemma}
\newtheorem{prop}{Proposition}
\newtheorem{cor}{Corollary}

\NewMarkClass{proof}
\makeatletter
\def\ps@proofs{\ps@plain
  \def\@oddhead{\normalfont\small\IfMarksEqualTF{proof}{top}{first}{\TopMark{proof}}{}}%
  \let\@evenhead\@oddhead}
\makeatother
\newcommand{\statement}[2]{\hyperref[#2]{#1~\ref*{#2}, p.~\pageref*{#2}}}
\newcommand{\proofsection}[3]{%
  \section[#1\texorpdfstring{ (#2~\protect\ref*{#3})}{}]{#1\hfill{\normalfont\small\statement{#2}{#3}}}%
  \InsertMark{proof}{#1\hfill\protect\statement{#2}{#3}}}

\newcommand{\ropt}{r_*}
\newcommand{\eone}{\mathcal H}
\newcommand{\energy}{\mathcal E}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\operatorname{E}}
\renewcommand{\Pr}{\operatorname{P}}
\newcommand{\one}{\mathbf 1}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\dd}{\,\mathrm d}

\title{Exact and Approximate Constructions of Gaussian Support Points}
\hypersetup{pdftitle={Exact and Approximate Constructions of Gaussian Support Points},pdfauthor={Yunqin Zhu}}
\author{Yunqin Zhu\\[2pt]
\normalsize Georgia Institute of Technology\\
\normalsize\href{mailto:yzhu812@gatech.edu}{\texttt{yzhu812@gatech.edu}}}
\date{}

\begin{document}
\addtocontents{toc}{\protect\setcounter{tocdepth}{-1}}
\maketitle

\begin{abstract}
Support points approximate a probability distribution by an equally weighted set of points that minimizes energy distance. We study how to construct $n$ such points for the standard Gaussian in $\mathbb R^d$ without optimizing all $nd$ coordinates. For $2\le n\le d+1$, the only minimizers are centered regular simplices of a unique radius, even if the weights can vary. For arbitrary $d$ and $n$, we give an $O(nd)$ algorithm whose expected energy distance is within a universal constant factor of the equal-weight minimum. The algorithm balances point counts in successive subdivisions of the unit cube and then applies the Gaussian quantile function. In dimensions $d\ge2$ the guarantee holds even against designs with arbitrary weights. On the line, midpoint quantiles are exact.
\end{abstract}

\section{Introduction}\label{sec:intro}

Suppose we want to replace a probability distribution $P$ on $\R^d$ by $n$ points so that the same simple average can approximate many expectations,
\[
 \E_{Z\sim P} f(Z) \ \approx\ \frac1n\sum_{i=1}^n f(x_i).
\]
Such a rule can compress a long posterior sample or reduce the number of runs of an expensive simulation~\citep{mak2018SupportPoints}. When the functions of interest are unknown in advance, a natural approach is to match the distribution itself. The \emph{support points} of \citet{mak2018SupportPoints} do this by minimizing energy distance to $P$, which measures the integrated squared error in estimating half-space probabilities~\citep[Theorem~4]{gerber2025DensityEstimationUsing}.

Support points are usually computed by numerical optimization over all $nd$ coordinates. The objective is not convex, so a search may stop at a local minimum, and its final value does not reveal how much a better arrangement would save. We therefore ask two questions about the standard Gaussian distribution. Can good points be written down without a search? And how close are they to the best possible ones? The answer depends on how many points there are.

\paragraph{Few points.} If $2\le n\le d+1$, the problem has an exact solution. The support points are the vertices of a regular simplex centered at the origin, and only its radius has to be computed, from one equation in one variable. No other arrangement does equally well, even if the points may carry different weights (Theorem~\ref{thm:simp}).

\paragraph{Many points.} For larger $n$ the exact solution is unknown in general. We give a randomized construction that spreads the points evenly over the unit cube and then maps each coordinate to the Gaussian scale. Its cost is proportional to the $nd$ numbers that have to be written down. Its expected energy distance is at most a constant times the smallest possible value for equal weights, and the constant depends on neither $d$ nor $n$ (Theorem~\ref{thm:many}). To prove this, we need a lower bound that holds for every choice of $n$ points. This bound can also be computed in advance, and it tells us when further optimization is not worthwhile (Theorem~\ref{thm:finite}).

\paragraph{Unequal variances.} The simplex result extends to Gaussian distributions with unequal variances and to several other elliptical families. In this setting the optimal points always lie in a subspace spanned by leading principal directions (Theorem~\ref{thm:span}). It is then tempting to project the distribution onto this subspace before computing the points. We show that this changes the solution and can make it much worse, because the discarded variance still affects how far from the center the points should lie.

\paragraph{Related work.}
Energy distance is proportional to a squared maximum mean discrepancy for an appropriate kernel~\citep[Theorem~22]{sejdinovic2013EquivalenceDistancebasedRKHSbased}. Kernel methods can add points sequentially~\citep{chen2010SupersamplesKernelHerding}, optimize quadrature weights~\citep{huszar2012OptimallyweightedHerdingBayesian}, select representative points from a sample~\citep{teymur2021OptimalQuantisationProbability,dwivedi2024KernelThinning} or move weighted points by gradient flow~\citep{belhadji2026WeightedQuantizationUsing}. These methods apply to general distributions. We restrict attention to the Gaussian and related distributions, where we can compare a construction directly with the global optimum.

Most theory for fixed dimension concerns the rate at which the error decreases as $n$ grows. Earlier work treats discrete approximation on the line~\citep{barbiero2023DiscreteApproximationsContinuous} and consistency~\citep{fornasier2016ConsistencyProbabilityMeasure}. For Ahlfors regular measures of dimension $s$ with connected support, \citet[Theorem~1.1]{colasanto2026SharpRatesMMD} obtain the equal-weight rate $n^{-1-1/s}$ after squaring their discrepancy for the distance kernel. The Gaussian has unbounded support, but for fixed $d\ge2$ the corresponding rate $n^{-1-1/d}$ follows from a transport estimate of \citet[Theorem~1.7]{quattrocchi2024AsymptoticsOptimalEmpirical}, as we explain in Appendix~\ref{sec:manyproof}. Our aim is to control the error also when $d$ grows with $n$. The lower bound uses spherical moments as in discrepancy estimates~\citep{bilyk2025LowerBoundsSpherical}. The construction balances binary digits, whose effect on variance we analyze through Walsh expansions~\citep{pan2026DimensionIndependentConvergence}.

Regular simplices and principal subspaces also appear in related problems. Regular simplices minimize certain energies of particles that attract and repel each other~\citep{lim2021IsodiametryVarianceRegular,davies2023ClassifyingMinimumEnergy}. In our problem the attraction comes from the target distribution, and the number of points is fixed. The fixed number of points also distinguishes the problem from finding an equilibrium measure in a radial external field~\citep{chafai2025RieszEnergyRadial}. \emph{Principal points} minimize the expected squared distance to the nearest point~\citep{flury1990PrincipalPoints}. For elliptical distributions with finite second moments they also span a principal subspace~\citep{tarpey1995PrincipalPointsSelfConsistent}, and \citet{tarpey1995PrincipalPointsSymmetrical} gives related results under symmetry. There, projecting the distribution onto the subspace first does no harm, because the squared distance splits into two separate terms.

\paragraph{Outline.} Section~\ref{sec:results} defines the problem and the scale on which we measure error. Section~\ref{sec:few} treats few points and Section~\ref{sec:bounds} many points. Section~\ref{sec:unequal} discusses unequal variances, and Section~\ref{sec:probabilities} reports numerical comparisons. All longer proofs are given in the appendices.

\section{The problem and the scale of error}\label{sec:results}

A \emph{design} with at most $n$ points is a probability measure
\[
 Q=\sum_{i=1}^n w_i\delta_{x_i},\qquad x_i\in\R^d,\quad w_i\ge0,\quad\sum_iw_i=1.
\]
Let $X,X'\sim Q$ and $Z,Z'\sim P$ be independent with finite first moments. The energy distance~\citep[Definition~1]{szekely2013EnergyStatisticsClass} is
\begin{equation}\label{eq:energy}
 \energy(Q,P)=2\E\norm{X-Z}-\E\norm{X-X'}-\E\norm{Z-Z'}.
\end{equation}
It is nonnegative and vanishes only if $Q=P$. Since the last term does not depend on $Q$, we can equivalently minimize
\begin{equation}\label{eq:cost}
 J(Q)=2\sum_i w_i V(x_i)-\sum_{i,j}w_iw_j\norm{x_i-x_j},
 \qquad V(x)=\E\norm{x-Z}.
\end{equation}
The first term draws the points toward the mass of $P$, and the second pushes them apart. A minimizer exists both for prescribed weights and when the weights can vary~\citep[Corollary~14 and Proposition~15]{turinici2025HuberenergyMeasureQuantization}.

The size of the energy distance is hard to interpret on its own. We therefore compare it with random sampling. The expected energy distance of $n$ independent draws from $P$ with equal weights is $\E\norm{Z-Z'}/n$. Whenever this is positive, we define the \emph{relative energy distance}
\begin{equation}\label{eq:relative-def}
 R(Q)=\frac{\energy(Q,P)}{\E\norm{Z-Z'}/n} .
\end{equation}
Independent sampling has $R=1$ on average, and smaller values are better. A value of $1/2$, for example, means that the design has half the expected energy distance of a random sample of the same size. Since a finite design cannot equal a continuous distribution, even the best value of $R$ is positive.

\paragraph{Target distributions.}
The standard Gaussian distribution $N(0,I_d)$ is our main example. Some results hold more generally for elliptical distributions. Translations and rotations preserve both distances in \eqref{eq:cost}, and a common rescaling multiplies them by the same factor. We may therefore assume that an elliptical distribution $P$ is centered at zero and work in principal coordinates with
\[
 Z=\Sigma^{1/2}Y,\qquad \Sigma=\operatorname{diag}(\lambda_1,\ldots,\lambda_d),
 \qquad 1=\lambda_1\ge\cdots\ge\lambda_d\ge0 .
\]
Write $Y=TU$ with $U$ uniform on the unit sphere and an independent positive radius $T$ of finite mean. On the line we assume a symmetric density positive near zero. We take $\Sigma$ positive definite, allowing singular $\Sigma$ as well for standard Gaussian $Y$. In that case $\Sigma$ is the covariance matrix of $Z$, and $\Sigma=I_d$ gives the standard Gaussian.

\section{Few points: an exact solution}\label{sec:few}

We begin with the standard Gaussian and ask which shape the points should form. Suppose first that all points have the same distance $r$ from the origin and equal weights. By symmetry, every point then has the same mean distance to the Gaussian, so the first term of \eqref{eq:cost} depends only on $r$. What remains is to make the pairwise distances as large as possible. Write $x_i=ru_i$ with unit vectors $u_i$. Then
\[
 \sum_{i<j}\norm{u_i-u_j}^2=n^2-\Big\|\sum_i u_i\Big\|^2\le n^2 .
\]
By Cauchy--Schwarz, the sum of the distances themselves is largest when the vectors sum to zero and all pairwise distances are equal. These two conditions describe a regular simplex centered at the origin. It fits into $\R^d$ exactly when $n\le d+1$.

It remains to choose the radius. At radius one, the regular simplex has $\binom n2$ equal edges whose squared lengths sum to $n^2$. Thus a simplex of radius $r$ has edge length $r/\rho_n$. Two independent uniform draws from the vertices are distinct with probability $1-1/n$, so their mean distance is $(1-1/n)r/\rho_n=2\rho_n r$. Writing $g(r)=V(re_1)$ for the mean distance from a vertex to a Gaussian draw, we obtain
\[
 J(Q)=2[g(r)-\rho_n r],\qquad \rho_n=\sqrt{\frac{n-1}{2n}} .
\]
Differentiating with respect to $r$ gives one equation for the optimal radius $\ropt$,
\begin{equation}\label{eq:parameters}
 g'(\ropt)=\rho_n .
\end{equation}

So far we have only compared points at a common distance from the origin. The following theorem shows that nothing is gained by giving up this restriction. Points at different distances, other shapes and unequal weights are all strictly worse. The theorem also covers the elliptical distributions of Section~\ref{sec:results}. There, $e_1$ may be any unit vector in the eigenspace of the largest eigenvalue, and the simplex has to fit into this eigenspace.

\begin{thm}[{\hyperref[sec:squares]{Regular simplices}}]\label{thm:simp}
Let $Y$ be standard Gaussian, multivariate Student $t$ with $\nu\ge d+1$ degrees of freedom, or uniform on the unit ball or unit sphere ($d\ge2$ for the sphere). The Student density is proportional to $(1+\norm y^2/\nu)^{-(\nu+d)/2}$. Let $\eone$ be the eigenspace of $\Sigma$ for its largest eigenvalue. If $2\le n\le\dim\eone+1$, then the global minimizers of \eqref{eq:cost} are exactly the centered regular simplices in $\eone$ with weight $1/n$ at each vertex and radius $\ropt$, the unique positive solution of \eqref{eq:parameters}.
\end{thm}

For the standard Gaussian, $\eone$ is the whole space and the theorem covers $2\le n\le d+1$. If the largest eigenvalue is simple, it still covers $n=2$, and the optimal pair lies on the longest axis.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,point/.style={fill=ink},every node/.style={font=\small}]
 \begin{scope}[xshift=-4.85cm]
  \foreach \a in {.62,1.24,1.86} \draw[black!27] (0,0) ellipse [x radius=\a cm,y radius=.50*\a cm];
  \draw[ink,thick] (-.85,0)--(.85,0);
  \foreach \x in {-.85,.85} \fill[point] (\x,0) circle (2.45pt);
  \fill (0,0) circle (1.15pt);
  \node at (0,-1.57) {Two points on a long axis};
 \end{scope}
 \begin{scope}
  \draw[black!30] (0,0) circle (1.17);
  \draw[ink,thick] (0:1.17)--(120:1.17)--(240:1.17)--cycle;
  \draw[ink] (0,0)--(0:1.17);
  \node[ink] at (.37,.16) {$\ropt$};
  \node[ink] at (-.83,0) {$L$};
  \fill (0,0) circle (1.15pt);
  \foreach \a in {0,120,240} \fill[point] (\a:1.17) circle (2.45pt);
  \node at (0,-1.57) {Three points in a plane};
 \end{scope}
 \begin{scope}[xshift=4.55cm]
  \coordinate (o) at (0,-.53);
  \coordinate (a) at (1.36,-.53);
  \coordinate (b) at (-.68,-.08);
  \coordinate (c) at (-.68,-.98);
  \coordinate (p) at (0,1.248);
  \fill[ink!6] (a)--(b)--(c)--cycle;
  \draw[ink,densely dashed] (b)--(a);
  \draw[ink,thick] (a)--(c)--(b);
  \draw[black!65] (b)--(p)--(c);
  \draw[black!65] (p)--node[right,black] {$L$} (a);
  \draw[dashed] (o)--node[right,midway,inner sep=2pt] {$h$} (p);
  \draw[ink] (o)--(a);
  \node[ink] at (.63,-.92) {$\ropt$};
  \draw[black!65] (0,-.39)--(.14,-.39)--(.14,-.53);
  \fill (o) circle (1.15pt);
  \foreach \v in {a,b,c} \fill[point] (\v) circle (2.45pt);
  \draw[fill=white,thick] (p) circle (2.6pt);
  \node at (.23,-1.57) {One extra vertex};
 \end{scope}
\end{tikzpicture}
\caption{Optimal designs for two and three points. The open circle in the last panel is an auxiliary vertex at height $h$ above the triangle. Since $h^2+\ropt^2=L^2$, all six edges of the tetrahedron have length $L$. Only the vertices of the base triangle carry weight.}\label{fig:simplices}
\end{figure}

The idea of the proof is to replace the whole distribution $P$ by a single additional point. Let $L=\ropt/\rho_n$ be the edge length of the optimal simplex. Add one dimension to the space and place a point above the center of the simplex at height $h=\sqrt{L^2-\ropt^2}$. Its distance to every vertex is then $L$, so together with the vertices it forms a regular simplex with $n+1$ vertices (Figure~\ref{fig:simplices}). We show that the distance to this auxiliary point, up to a constant, never exceeds the mean distance $V$ to the distribution and agrees with it at the vertices. This reduces the theorem to an inequality about a single point and $n$ weighted points, which we prove as Proposition~\ref{prop:simplex} in Appendix~\ref{sec:squares}.

To construct the points, we use the vectors $e_i-\one/n$ in $\R^n$. They form a regular simplex in the hyperplane orthogonal to $\one$, and this hyperplane has an explicit orthonormal basis (Appendix~\ref{sec:directions}). After scaling to length $\ropt$, no further optimization is needed.

\section{Many points: a construction with a guarantee}\label{sec:bounds}

If $n>d+1$, a regular simplex no longer fits into $\R^d$. For the rest of this section let $P=N(0,I_d)$. Since we cannot compute the minimum of $R$, we first bound it from below. We then describe a construction whose expected error stays within a constant factor of this bound for every $d\ge2$.

\subsection{How small can the error be?}

Write $R^*_{d,n}$ for the smallest value of $R$ over all designs with at most $n$ points and arbitrary weights. Two effects keep this value away from zero. First, when $n$ is large compared with $d$, the directions of the points cannot all be far apart. Second, even a very large number of points leaves small regions of space uncovered. Each effect gives one term in the following bound.

\begin{thm}[{\hyperref[sec:finiteproof]{Finite Gaussian bound}}]\label{thm:finite}
For $d,n\ge1$, put $M_d=\E\norm Z/\sqrt d$ for $Z\sim P$. Then
\begin{equation}\label{eq:finite}
 R^*_{d,n}\ge L_{d,n}:=\frac1{M_d}\max\left\{
 \frac{H_0 A}{1+\kappa A/n},\;
 \frac{1}{2\sqrt{\pi d\,[(4n)^{2/d}-1]}}\right\}.
\end{equation}
Appendix~\ref{sec:finiteproof} gives the constants $H_0,\kappa$ and the directional bound $A$. Only $A$ depends on $n$.
\end{thm}

In the first term, $A$ measures how much the directions interfere with each other. The other two constants are harmless, since $H_0\le1$ tends to one as $d$ grows and $\kappa<7$. The second term takes over when $n$ is very large. All quantities are explicit, so the bound can be evaluated before a single point is placed.

The bound tells us when to stop optimizing. If a design has relative energy distance $R(Q)$, then no search over points and weights can reduce it by more than the fraction
\begin{equation}\label{eq:stopping}
 \frac{R(Q)-R^*_{d,n}}{R(Q)}\le 1-\frac{L_{d,n}}{R(Q)} .
\end{equation}
For example, place $n=200$ points at $\pm re_1,\ldots,\pm re_d$ in dimension $d=100$ and choose the best $r$. This design has $R=0.333$, while $L_{100,200}=0.327$. Any further improvement is therefore at most $2\%$.

\subsection{The construction}\label{sec:many}

On the line the best equal-weight points are known. They are the Gaussian quantiles at the midpoints $(i-1/2)/n$~\citep[Proposition~24]{turinici2025HuberenergyMeasureQuantization}. To see this, let $F$ and $G$ be the distribution functions of the target and the design. Integrating $|x-y|=\int_{\R}|\one\{x\le t\}-\one\{y\le t\}|^2\dd t$ gives
\begin{equation}\label{eq:cdf}
 \energy(Q,P)=2\int_{\R}(F-G)^2\dd t ,
\end{equation}
and rounding $F$ to the nearest multiple of $1/n$ minimizes the integrand at every $t$.

This suggests a construction in higher dimensions. We spread $n$ points as evenly as possible over the unit cube $[0,1]^d$ and then apply the standard normal quantile function $\Phi^{-1}$ to every coordinate. The uniform distribution on the cube becomes the standard Gaussian, and equal volumes become equal probabilities. The difficulty is that a regular grid needs at least $2^d$ points, which is far too many in high dimension. We therefore balance single coordinates completely, and groups of coordinates only as far as the number of points allows. Algorithm~\ref{alg:digital} gives the construction for $d\ge2$.

\begin{algorithm}[tbp]
\caption{Balanced digits for the standard Gaussian}\label{alg:digital}
\begin{algorithmic}[1]
\Require dimension $d\ge2$ and number of points $n\ge1$
\Ensure points $x_1,\ldots,x_n\in\R^d$, each with weight $1/n$
\State assign all $n$ points to the unit cube $[0,1]^d$
\While{some box contains $N>256^d$ points}\label{line:split}
 \State choose its side $[a,b]$ with the largest value of $(b-a)/\min(b,1-a)$
 \State cut this side in the ratio $\lfloor N/2\rfloor:\lceil N/2\rceil$ and give the two parts these numbers of points
\EndWhile
\For{each box, with $N$ points}
 \State $m\gets\lceil\log_2N\rceil$
 \For{each coordinate $i=1,\ldots,d$ and each digit position $j=1,\ldots,m$}
  \State draw at most $256$ balanced candidates for digit $j$ of coordinate $i$\label{line:draw}
  \State keep the candidate that best separates points that are close in the digits chosen so far\label{line:score}
  \State with probability $1/2$, flip this digit for all $N$ points\label{line:flip}
 \EndFor
 \State give each point a uniform position within the small cell described by its digits\label{line:jitter}
 \State rescale the coordinates from $[0,1]$ to the sides of the box
\EndFor
\State \Return the points after applying $\Phi^{-1}$ to every coordinate
\end{algorithmic}
\end{algorithm}

The loop in line~\ref{line:split} is rarely needed. Already in dimension three, one box can hold more than $16$ million points. Within a box, the position of a point along each side is a binary number with $m$ digits. The first digit tells in which half the point lies, the first two digits in which quarter, and so on. In line~\ref{line:draw}, \emph{balanced} means that each complete group of $2^j$ consecutive points visits all $2^j$ equal subintervals of a side exactly once. The leading digits of several coordinates are also balanced jointly, as far as $N$ permits. Appendix~\ref{sec:boxes} states both conditions precisely, and Appendix~\ref{sec:score} defines the score used in line~\ref{line:score} and shows that the running time is $O(nd)$.

Figure~\ref{fig:digits} shows an example with $16$ points in the plane. Every one of the $16$ vertical strips contains one point, and so does every horizontal strip. The balance survives line~\ref{line:flip}, because flipping a digit for all points only exchanges the two halves of each interval. Together with line~\ref{line:jitter}, the flips make each single point uniformly distributed in its box. Averages over the design are therefore unbiased.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[font=\small]
\begin{scope}[x=4cm,y=4cm]
 \foreach \k in {1,...,15} \draw[black!12,very thin] (\k/16,0)--(\k/16,1) (0,\k/16)--(1,\k/16);
 \foreach \k in {1,2,3} \draw[black!38,thin] (\k/4,0)--(\k/4,1) (0,\k/4)--(1,\k/4);
 \draw[black!60] (0,0) rectangle (1,1);
 \fill[ink] (0.637,0.270) circle[radius=1.9pt] (0.041,0.017) circle[radius=1.9pt] (0.813,0.913) circle[radius=1.9pt] (0.607,0.729) circle[radius=1.9pt] (0.544,0.935) circle[radius=1.9pt] (0.816,0.003) circle[radius=1.9pt] (0.857,0.034) circle[radius=1.9pt] (0.730,0.176) circle[radius=1.9pt] (0.863,0.541) circle[radius=1.9pt] (0.300,0.423) circle[radius=1.9pt] (0.028,0.124) circle[radius=1.9pt] (0.671,0.647) circle[radius=1.9pt] (0.615,0.384) circle[radius=1.9pt] (0.997,0.981) circle[radius=1.9pt] (0.686,0.650) circle[radius=1.9pt] (0.688,0.389) circle[radius=1.9pt];
 \node at (.5,-.11) {Independent uniform draws};
\end{scope}
\begin{scope}[xshift=5cm,x=4cm,y=4cm]
 \foreach \k in {1,...,15} \draw[black!12,very thin] (\k/16,0)--(\k/16,1) (0,\k/16)--(1,\k/16);
 \foreach \k in {1,2,3} \draw[black!38,thin] (\k/4,0)--(\k/4,1) (0,\k/4)--(1,\k/4);
 \draw[black!60] (0,0) rectangle (1,1);
 \fill[ink] (0.331,0.167) circle[radius=1.9pt] (0.887,0.871) circle[radius=1.9pt] (0.085,0.257) circle[radius=1.9pt] (0.664,0.745) circle[radius=1.9pt] (0.840,0.122) circle[radius=1.9pt] (0.406,0.902) circle[radius=1.9pt] (0.601,0.500) circle[radius=1.9pt] (0.184,0.529) circle[radius=1.9pt] (0.735,0.219) circle[radius=1.9pt] (0.033,0.799) circle[radius=1.9pt] (0.963,0.358) circle[radius=1.9pt] (0.294,0.683) circle[radius=1.9pt] (0.195,0.046) circle[radius=1.9pt] (0.558,0.998) circle[radius=1.9pt] (0.438,0.429) circle[radius=1.9pt] (0.811,0.622) circle[radius=1.9pt];
 \node at (.5,-.11) {Balanced digits};
\end{scope}
\begin{scope}[xshift=12cm,yshift=2cm,x=.62cm,y=.62cm]
 \foreach \r in {1,2,3} \draw[black!30] (0,0) circle[radius=\r];
 \fill[ink] (-0.437,-0.966) circle[radius=1.9pt] (1.213,1.133) circle[radius=1.9pt] (-1.370,-0.654) circle[radius=1.9pt] (0.424,0.660) circle[radius=1.9pt] (0.995,-1.164) circle[radius=1.9pt] (-0.237,1.291) circle[radius=1.9pt] (0.257,-0.001) circle[radius=1.9pt] (-0.899,0.072) circle[radius=1.9pt] (0.628,-0.777) circle[radius=1.9pt] (-1.837,0.838) circle[radius=1.9pt] (1.792,-0.363) circle[radius=1.9pt] (-0.540,0.477) circle[radius=1.9pt] (-0.861,-1.689) circle[radius=1.9pt] (0.146,2.877) circle[radius=1.9pt] (-0.155,-0.179) circle[radius=1.9pt] (0.883,0.312) circle[radius=1.9pt];
 \node at (0,-3.94) {After applying $\Phi^{-1}$};
\end{scope}
\end{tikzpicture}
\caption{The construction for $n=16$ points in the plane. Left: independent draws leave some regions empty and crowd others. Middle: with balanced digits, each of the $16$ columns and each of the $16$ rows contains exactly one point. In this example the same is true for the $16$ larger squares. Right: the points of the middle panel on the Gaussian scale, with circles of radius $1$, $2$ and $3$.}\label{fig:digits}
\end{figure}

\subsection{The guarantee}\label{sec:guarantee}

Write $R^{\rm eq}_{d,n}$ for the best score with $n$ equal weights. We compare the algorithm with this minimum and with $R^*_{d,n}$, which allows the weights to vary.

\begin{thm}[{\hyperref[sec:manyproof]{Uniform approximation}}]\label{thm:many}
For $d\ge2$ and $n\ge1$, Algorithm~\ref{alg:digital} returns an equal-weight design $Q$ in $O(nd)$ time with
\[
 R^*_{d,n}\le R^{\rm eq}_{d,n}\le \E R(Q)\le C R^*_{d,n}
\]
for a universal constant $C$. For $d=1$, the midpoint quantiles attain $R^{\rm eq}_{1,n}$ exactly and take $O(n)$ time.
\end{thm}

The proof also gives the order of the error. To express it in terms of $d$ and $n$, count the ways to distribute at most $j$ digits among $d$ coordinates. Take the smallest positive integer $j$ for which this count satisfies $\binom{d+j}{j}\ge n$, and set $p=p_{d,n}=\min\{j,d\}$. Thus $p=1$ when $n\le d+1$.

Write $a\asymp b$ if their ratio lies between two positive constants independent of $d$ and $n$. Then
\begin{equation}\label{eq:ratio-main}
 R^*_{d,n}\asymp L_{d,n}\asymp \frac{n^{-1/d}}{\sqrt p},
 \qquad
 R^{\rm eq}_{d,n}\asymp R^*_{d,n}+\frac{\sqrt{\log n}}{n}.
\end{equation}
The two factors have different roles. The first, $n^{-1/d}$, is the side length of a cube of volume $1/n$. When this length is close to one, most of the gain comes from balancing several coordinates jointly, which gives the factor $1/\sqrt p$. The additional term for equal weights matters only on the line, where equal weights cannot follow the thin Gaussian tails closely.

The theorem also answers a practical question. How many points are needed before a careful design is much better than random sampling?

\begin{cor}[Comparison with independent sampling]\label{cor:threshold}
For the design in Theorem~\ref{thm:many} and any sequence of dimensions and point counts,
\[
 \E R(Q)\longrightarrow0
 \quad\Longleftrightarrow\quad R^*_{d,n}\longrightarrow0
 \quad\Longleftrightarrow\quad \frac{\log n}{\log(d+1)}\longrightarrow\infty .
\]
\end{cor}

In words, if $d$ grows, then $n$ must grow faster than every fixed power of $d$. With fewer points, even the best design has an error of the same order as random sampling, and only the constant can be improved. The proof is given at the end of Appendix~\ref{sec:manyproof}.

The theorem counts arithmetic operations, random draws and evaluations of $\Phi^{-1}$ at unit cost. Its constant $C$ is not explicit, but for a given design \eqref{eq:stopping} gives a numerical bound. If $n\le d+1$, the exact solution of Theorem~\ref{thm:simp} should be used instead.

\paragraph{Keeping a common radius.}
One can also extend the simplex in a different way, by keeping all points at the same distance from the origin, except possibly one at the origin, and only choosing their directions. In Appendix~\ref{sec:commonproof} we construct such designs from several smaller simplices and other symmetric groups of points. They are asymptotically optimal if $n/d\to\infty$ and $n/d^2\to0$ (Theorem~\ref{thm:ratio}), and they are good starting points for a numerical search. They cannot be used for all $n$, however. The length of a Gaussian vector varies, and once $n$ grows faster than $d^2$, ignoring this variation costs more than random sampling itself.

\section{Unequal variances}\label{sec:unequal}

We return to the elliptical distributions of Section~\ref{sec:results}. If the variances differ, some directions are more important than others. The first result says which directions the points use.

\begin{thm}[{\hyperref[sec:span]{Principal subspaces}}]\label{thm:span}
Let the weights $w_1,\ldots,w_n$ be fixed, and let $x_1,\ldots,x_n$ be a local minimum of \eqref{eq:cost} with respect to the locations. Then the affine hull of the points with positive weight contains the origin. If its dimension is $k$, then it is spanned by the first $k$ vectors of some orthonormal basis of eigenvectors of $\Sigma$ whose eigenvalues are in nonincreasing order.
\end{thm}

Since the affine hull of $n$ points has dimension at most $n-1$, we can restrict the search to the first $\min(d,n-1)$ principal directions. When $n\le d$, this reduces the number of coordinates to optimize from $nd$ to $n(n-1)$.

\paragraph{Why projecting first is a mistake.}
Let $S$ be the subspace that contains the points, and write $Z_S$ for the projection of $Z$ onto $S$. It is tempting to forget the remaining directions and to compute the points for $Z_S$ alone. But for $x\in S$,
\[
 V(x)=\E\sqrt{\norm{Z_S-x}^2+\norm{Z-Z_S}^2}.
\]
The second term does not depend on $x$, but it stands under the square root. When it is large, moving $x$ away from the center costs little, and the optimal points lie far out. Without it they stay much closer to the center. For $100$ points and a standard Gaussian in dimension $10{,}000$, projecting first gives $65$ times the optimal energy distance (Section~\ref{sec:projection}). \citet{hanebeck2009DiracMixtureApproximation} observe a similar sensitivity to unequal scales for a multivariate Cram\'er--von Mises criterion.

\paragraph{Nearly optimal simplices.}
The \emph{effective rank} $\tau=\operatorname{tr}\Sigma/\lambda_{\max}(\Sigma)$ compares the sum of the eigenvalues with the largest one. Under our normalization $\lambda_1=1$, so $\tau=\operatorname{tr}\Sigma$.

Theorem~\ref{thm:simp} requires $n-1$ equal leading eigenvalues. If they differ, we can still place a regular simplex in the first $n-1$ principal directions. Equation~\eqref{eq:parameters} still has a unique solution $\ropt$, and we set $J_0=2g(\ropt)-2\rho_n\ropt$, which is the value that $J$ would take if every vertex were as close to the distribution on average as the point $\ropt e_1$ on the longest axis.

\begin{thm}[{\hyperref[sec:near]{Nearly optimal simplices}}]\label{thm:near}
Let $Y$ be as in Theorem~\ref{thm:simp} and let $n\ge2$. Then every design $Q$ with at most $n$ points satisfies $J(Q)\ge J_0$. Suppose further that $n\le d+1$, $\lambda_{n-1}>0$ and $\tau>1$, with $d\ge3$ for the sphere. Then every centered regular simplex $Q$ of radius $\ropt$ in the span of the first $n-1$ principal directions, with equal weights, satisfies
\begin{equation}\label{eq:order-near}
 0\le \frac{J(Q)-J_0}{\E\norm{Z-Z'}}\le \frac{c_Y}{\tau-1},
\end{equation}
where $c_Y=\sqrt2/e<0.53$ if $Y$ is Gaussian and $c_Y=3/2$ in the other cases.
\end{thm}

Since $J_0$ bounds every design from below, multiplying \eqref{eq:order-near} by $n$ shows that the simplex is within $c_Y n/(\tau-1)$ of the minimum of $R$. This gap is small when $n$ is small compared with the effective rank.

\paragraph{A random alternative.}
For a Gaussian target we can avoid computing principal directions. Shift an independent sample so that its mean equals the target mean, then shrink all deviations from that mean by $\sqrt{n/(n+1)}$. Theorem~\ref{thm:half} in Appendix~\ref{sec:half} shows that the resulting design $\hat Q$ satisfies
\[
 \eta_n-\frac{2n}{3\tau}\le\min_Q R(Q)\le\E R(\hat Q)=\eta_n,\qquad
 \eta_n=\frac1{1+\sqrt{1+1/n}}<\frac12 .
\]
This correction more than halves the expected error of independent sampling. Even with freely chosen points and weights, the most one can save over this mean is $2n/(3\tau)$.

\paragraph{Estimated parameters.}
In practice the mean and the covariance matrix are often estimated from data. Appendix~\ref{sec:plugin} shows that this has little effect if the number of observations is large compared with $n$, whatever the dimension.

\section{Numerical comparisons}\label{sec:probabilities}

We first study how the error of our constructions decreases with the number of points. We then measure the cost of projecting first, for known variances and for a covariance matrix estimated from images.

\subsection{How the error decreases with the number of points}

Scrambled Sobol sequences are a standard way to fill the unit cube evenly. We apply the normal quantile transform to their first $n$ points and compare them with our construction. Figure~\ref{fig:sobol} shows the results together with the lower bound and, where it is available, the exact solution.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[font=\footnotesize]
 \begin{scope}[xshift=0.00cm,x=0.3611cm,y=3.6111cm]
  \fill[black!11] (0,0) -- (0.000,0.0404) -- (0.700,0.0315) -- (1.524,0.0235) -- (2.392,0.0174) -- (3.375,0.0123) -- (4.476,0.0084) -- (5.741,0.0054) -- (7.219,0.0032) -- (9.000,0.0017) -- (9,0) -- cycle;
  \draw[black!50,line width=.6pt] plot coordinates {(0.000,0.0404) (0.700,0.0315) (1.524,0.0235) (2.392,0.0174) (3.375,0.0123) (4.476,0.0084) (5.741,0.0054) (7.219,0.0032) (9.000,0.0017)};
  \draw[black!12] (0,0.25)--(9,0.25);
  \draw[black!12] (0,0.5)--(9,0.5);
  \draw[black!12] (0,0.75)--(9,0.75);
  \draw[black!70,densely dotted,line width=.8pt] (0,1)--(9,1);
  \draw[black!55] (0,0)--(9,0) (0,0)--(0,1.05);
  \draw[black!55] (1,0)--++(0,-.06cm) node[below,black,inner sep=1.5pt] {$16$};
  \draw[black!55] (4,0)--++(0,-.06cm) node[below,black,inner sep=1.5pt] {$128$};
  \draw[black!55] (7,0)--++(0,-.06cm) node[below,black,inner sep=1.5pt] {$1024$};
  \node[left,inner sep=2pt] at (0,0) {$0$};
  \node[left,inner sep=2pt] at (0,0.25) {$0.25$};
  \node[left,inner sep=2pt] at (0,0.5) {$0.5$};
  \node[left,inner sep=2pt] at (0,0.75) {$0.75$};
  \node[left,inner sep=2pt] at (0,1) {$1$};
  \node[rotate=90,font=\small] at (-2.75,.5) {Relative energy distance $R$};
  \node[font=\small] at (4.5,1.13) {$d=2$};
  \draw[cB,line width=1pt] plot coordinates {(0.000,0.3370) (1.000,0.2261) (2.000,0.1674) (3.000,0.1192) (4.000,0.0884) (5.000,0.0619) (6.000,0.0448) (7.000,0.0319) (8.000,0.0231) (9.000,0.0163)};
  \markB at (0.000,0.3370) {};
  \markB at (1.000,0.2261) {};
  \markB at (2.000,0.1674) {};
  \markB at (3.000,0.1192) {};
  \markB at (4.000,0.0884) {};
  \markB at (5.000,0.0619) {};
  \markB at (6.000,0.0448) {};
  \markB at (7.000,0.0319) {};
  \markB at (8.000,0.0231) {};
  \markB at (9.000,0.0163) {};
  \draw[cA,line width=1pt] plot coordinates {(0.000,0.2928) (1.000,0.2221) (2.000,0.1496) (3.000,0.1060) (4.000,0.0727) (5.000,0.0515) (6.000,0.0356) (7.000,0.0254) (8.000,0.0187) (9.000,0.0139)};
  \markA at (0.000,0.2928) {};
  \markA at (1.000,0.2221) {};
  \markA at (2.000,0.1496) {};
  \markA at (3.000,0.1060) {};
  \markA at (4.000,0.0727) {};
  \markA at (5.000,0.0515) {};
  \markA at (6.000,0.0356) {};
  \markA at (7.000,0.0254) {};
  \markA at (8.000,0.0187) {};
  \markA at (9.000,0.0139) {};
 \end{scope}
 \begin{scope}[xshift=3.67cm,x=0.3611cm,y=3.6111cm]
  \fill[black!11] (0,0) -- (0.000,0.2631) -- (0.170,0.2669) -- (0.322,0.2687) -- (0.459,0.2687) -- (0.585,0.2672) -- (0.700,0.2644) -- (0.807,0.2605) -- (0.907,0.2557) -- (1.000,0.2500) -- (1.322,0.2442) -- (1.585,0.2381) -- (1.858,0.2301) -- (2.129,0.2202) -- (2.358,0.2100) -- (2.555,0.1997) -- (2.755,0.1876) -- (2.931,0.1754) -- (3.109,0.1613) -- (3.285,0.1454) -- (3.443,0.1294) -- (3.600,0.1116) -- (4.011,0.0988) -- (4.366,0.0843) -- (4.375,0.1042) -- (4.827,0.0949) -- (5.234,0.0835) -- (5.607,0.0698) -- (5.951,0.0535) -- (5.954,0.0805) -- (6.264,0.0720) -- (6.555,0.0622) -- (6.825,0.0512) -- (7.082,0.0385) -- (7.330,0.0376) -- (7.331,0.0574) -- (7.607,0.0472) -- (7.867,0.0357) -- (9.000,0.0320) -- (9,0) -- cycle;
  \draw[black!50,line width=.6pt] plot coordinates {(0.000,0.2631) (0.170,0.2669) (0.322,0.2687) (0.459,0.2687) (0.585,0.2672) (0.700,0.2644) (0.807,0.2605) (0.907,0.2557) (1.000,0.2500) (1.322,0.2442) (1.585,0.2381) (1.858,0.2301) (2.129,0.2202) (2.358,0.2100) (2.555,0.1997) (2.755,0.1876) (2.931,0.1754) (3.109,0.1613) (3.285,0.1454) (3.443,0.1294) (3.600,0.1116) (4.011,0.0988) (4.366,0.0843) (4.375,0.1042) (4.827,0.0949) (5.234,0.0835) (5.607,0.0698) (5.951,0.0535) (5.954,0.0805) (6.264,0.0720) (6.555,0.0622) (6.825,0.0512) (7.082,0.0385) (7.330,0.0376) (7.331,0.0574) (7.607,0.0472) (7.867,0.0357) (9.000,0.0320)};
  \draw[black!12] (0,0.25)--(9,0.25);
  \draw[black!12] (0,0.5)--(9,0.5);
  \draw[black!12] (0,0.75)--(9,0.75);
  \draw[black!70,densely dotted,line width=.8pt] (0,1)--(9,1);
  \draw[black!55] (0,0)--(9,0) (0,0)--(0,1.05);
  \draw[black!55] (1,0)--++(0,-.06cm) node[below,black,inner sep=1.5pt] {$16$};
  \draw[black!55] (4,0)--++(0,-.06cm) node[below,black,inner sep=1.5pt] {$128$};
  \draw[black!55] (7,0)--++(0,-.06cm) node[below,black,inner sep=1.5pt] {$1024$};
  \node[font=\small] at (4.5,1.13) {$d=8$};
  \draw[cB,line width=1pt] plot coordinates {(0.000,0.5017) (1.000,0.4687) (2.000,0.3934) (3.000,0.3538) (4.000,0.3026) (5.000,0.2790) (6.000,0.2553) (7.000,0.2332) (8.000,0.2254) (9.000,0.1992)};
  \markB at (0.000,0.5017) {};
  \markB at (1.000,0.4687) {};
  \markB at (2.000,0.3934) {};
  \markB at (3.000,0.3538) {};
  \markB at (4.000,0.3026) {};
  \markB at (5.000,0.2790) {};
  \markB at (6.000,0.2553) {};
  \markB at (7.000,0.2332) {};
  \markB at (8.000,0.2254) {};
  \markB at (9.000,0.1992) {};
  \draw[cA,line width=1pt] plot coordinates {(0.000,0.4870) (1.000,0.4243) (2.000,0.3586) (3.000,0.3165) (4.000,0.2873) (5.000,0.2601) (6.000,0.2374) (7.000,0.2180) (8.000,0.2010) (9.000,0.1850)};
  \markA at (0.000,0.4870) {};
  \markA at (1.000,0.4243) {};
  \markA at (2.000,0.3586) {};
  \markA at (3.000,0.3165) {};
  \markA at (4.000,0.2873) {};
  \markA at (5.000,0.2601) {};
  \markA at (6.000,0.2374) {};
  \markA at (7.000,0.2180) {};
  \markA at (8.000,0.2010) {};
  \markA at (9.000,0.1850) {};
  \draw[cC,line width=1pt] plot coordinates {(0.000,0.3592)};
  \markC at (0.000,0.3592) {};
 \end{scope}
 \begin{scope}[xshift=7.34cm,x=0.3611cm,y=3.6111cm]
  \fill[black!11] (0,0) -- (0.000,0.3312) -- (0.170,0.3394) -- (0.322,0.3457) -- (0.459,0.3505) -- (0.700,0.3570) -- (0.907,0.3603) -- (1.087,0.3613) -- (1.248,0.3608) -- (1.392,0.3589) -- (1.524,0.3562) -- (1.700,0.3507) -- (1.858,0.3440) -- (2.000,0.3364) -- (2.129,0.3376) -- (2.285,0.3376) -- (2.426,0.3360) -- (2.585,0.3320) -- (2.700,0.3277) -- (2.807,0.3223) -- (2.907,0.3162) -- (3.000,0.3094) -- (4.119,0.2937) -- (4.600,0.2859) -- (5.093,0.2759) -- (5.527,0.2644) -- (5.945,0.2499) -- (6.140,0.2416) -- (6.326,0.2326) -- (6.504,0.2230) -- (6.674,0.2125) -- (6.836,0.2014) -- (7.000,0.1889) -- (7.521,0.1826) -- (7.986,0.1746) -- (8.523,0.1720) -- (9.000,0.1687) -- (9,0) -- cycle;
  \draw[black!50,line width=.6pt] plot coordinates {(0.000,0.3312) (0.170,0.3394) (0.322,0.3457) (0.459,0.3505) (0.700,0.3570) (0.907,0.3603) (1.087,0.3613) (1.248,0.3608) (1.392,0.3589) (1.524,0.3562) (1.700,0.3507) (1.858,0.3440) (2.000,0.3364) (2.129,0.3376) (2.285,0.3376) (2.426,0.3360) (2.585,0.3320) (2.700,0.3277) (2.807,0.3223) (2.907,0.3162) (3.000,0.3094) (4.119,0.2937) (4.600,0.2859) (5.093,0.2759) (5.527,0.2644) (5.945,0.2499) (6.140,0.2416) (6.326,0.2326) (6.504,0.2230) (6.674,0.2125) (6.836,0.2014) (7.000,0.1889) (7.521,0.1826) (7.986,0.1746) (8.523,0.1720) (9.000,0.1687)};
  \draw[black!12] (0,0.25)--(9,0.25);
  \draw[black!12] (0,0.5)--(9,0.5);
  \draw[black!12] (0,0.75)--(9,0.75);
  \draw[black!70,densely dotted,line width=.8pt] (0,1)--(9,1);
  \draw[black!55] (0,0)--(9,0) (0,0)--(0,1.05);
  \draw[black!55] (1,0)--++(0,-.06cm) node[below,black,inner sep=1.5pt] {$16$};
  \draw[black!55] (4,0)--++(0,-.06cm) node[below,black,inner sep=1.5pt] {$128$};
  \draw[black!55] (7,0)--++(0,-.06cm) node[below,black,inner sep=1.5pt] {$1024$};
  \node[font=\small] at (4.5,1.13) {$d=32$};
  \draw[cB,line width=1pt] plot coordinates {(0.000,0.5526) (1.000,0.5288) (2.000,0.5019) (3.000,0.4668) (4.000,0.4092) (5.000,0.3761) (6.000,0.3628) (7.000,0.3567) (8.000,0.3528) (9.000,0.3480)};
  \markB at (0.000,0.5526) {};
  \markB at (1.000,0.5288) {};
  \markB at (2.000,0.5019) {};
  \markB at (3.000,0.4668) {};
  \markB at (4.000,0.4092) {};
  \markB at (5.000,0.3761) {};
  \markB at (6.000,0.3628) {};
  \markB at (7.000,0.3567) {};
  \markB at (8.000,0.3528) {};
  \markB at (9.000,0.3480) {};
  \draw[cA,line width=1pt] plot coordinates {(0.000,0.5328) (1.000,0.5006) (2.000,0.4690) (3.000,0.4251) (4.000,0.3744) (5.000,0.3490) (6.000,0.3339) (7.000,0.3178) (8.000,0.3044) (9.000,0.2920)};
  \markA at (0.000,0.5328) {};
  \markA at (1.000,0.5006) {};
  \markA at (2.000,0.4690) {};
  \markA at (3.000,0.4251) {};
  \markA at (4.000,0.3744) {};
  \markA at (5.000,0.3490) {};
  \markA at (6.000,0.3339) {};
  \markA at (7.000,0.3178) {};
  \markA at (8.000,0.3044) {};
  \markA at (9.000,0.2920) {};
  \draw[cC,line width=1pt] plot coordinates {(0.000,0.4556) (1.000,0.4306) (2.000,0.3703)};
  \markC at (0.000,0.4556) {};
  \markC at (1.000,0.4306) {};
  \markC at (2.000,0.3703) {};
 \end{scope}
 \begin{scope}[xshift=11.01cm,x=0.3611cm,y=3.6111cm]
  \fill[black!11] (0,0) -- (0.000,0.3440) -- (0.322,0.3646) -- (0.585,0.3793) -- (0.907,0.3946) -- (1.248,0.4074) -- (1.524,0.4151) -- (1.858,0.4214) -- (2.170,0.4240) -- (2.459,0.4235) -- (2.672,0.4213) -- (2.858,0.4180) -- (3.066,0.4128) -- (3.248,0.4067) -- (3.443,0.3986) -- (3.629,0.3890) -- (3.820,0.3773) -- (4.000,0.3642) -- (4.140,0.3642) -- (4.276,0.3629) -- (4.409,0.3603) -- (4.531,0.3566) -- (4.658,0.3513) -- (4.775,0.3451) -- (4.889,0.3375) -- (5.000,0.3287) -- (5.371,0.3229) -- (5.817,0.3176) -- (7.405,0.3040) -- (7.996,0.2979) -- (8.532,0.2907) -- (9.000,0.2822) -- (9,0) -- cycle;
  \draw[black!50,line width=.6pt] plot coordinates {(0.000,0.3440) (0.322,0.3646) (0.585,0.3793) (0.907,0.3946) (1.248,0.4074) (1.524,0.4151) (1.858,0.4214) (2.170,0.4240) (2.459,0.4235) (2.672,0.4213) (2.858,0.4180) (3.066,0.4128) (3.248,0.4067) (3.443,0.3986) (3.629,0.3890) (3.820,0.3773) (4.000,0.3642) (4.140,0.3642) (4.276,0.3629) (4.409,0.3603) (4.531,0.3566) (4.658,0.3513) (4.775,0.3451) (4.889,0.3375) (5.000,0.3287) (5.371,0.3229) (5.817,0.3176) (7.405,0.3040) (7.996,0.2979) (8.532,0.2907) (9.000,0.2822)};
  \draw[black!12] (0,0.25)--(9,0.25);
  \draw[black!12] (0,0.5)--(9,0.5);
  \draw[black!12] (0,0.75)--(9,0.75);
  \draw[black!70,densely dotted,line width=.8pt] (0,1)--(9,1);
  \draw[black!55] (0,0)--(9,0) (0,0)--(0,1.05);
  \draw[black!55] (1,0)--++(0,-.06cm) node[below,black,inner sep=1.5pt] {$16$};
  \draw[black!55] (4,0)--++(0,-.06cm) node[below,black,inner sep=1.5pt] {$128$};
  \draw[black!55] (7,0)--++(0,-.06cm) node[below,black,inner sep=1.5pt] {$1024$};
  \node[font=\small] at (4.5,1.13) {$d=128$};
  \draw[cB,line width=1pt] plot coordinates {(0.000,0.5668) (1.000,0.5466) (2.000,0.5338) (3.000,0.5186) (4.000,0.4941) (5.000,0.4460) (6.000,0.4111) (7.000,0.3842) (8.000,0.3724) (9.000,0.3666)};
  \markB at (0.000,0.5668) {};
  \markB at (1.000,0.5466) {};
  \markB at (2.000,0.5338) {};
  \markB at (3.000,0.5186) {};
  \markB at (4.000,0.4941) {};
  \markB at (5.000,0.4460) {};
  \markB at (6.000,0.4111) {};
  \markB at (7.000,0.3842) {};
  \markB at (8.000,0.3724) {};
  \markB at (9.000,0.3666) {};
  \draw[cA,line width=1pt] plot coordinates {(0.000,0.5414) (1.000,0.5225) (2.000,0.5083) (3.000,0.4916) (4.000,0.4667) (5.000,0.4259) (6.000,0.3833) (7.000,0.3563) (8.000,0.3479) (9.000,0.3378)};
  \markA at (0.000,0.5414) {};
  \markA at (1.000,0.5225) {};
  \markA at (2.000,0.5083) {};
  \markA at (3.000,0.4916) {};
  \markA at (4.000,0.4667) {};
  \markA at (5.000,0.4259) {};
  \markA at (6.000,0.3833) {};
  \markA at (7.000,0.3563) {};
  \markA at (8.000,0.3479) {};
  \markA at (9.000,0.3378) {};
  \draw[cC,line width=1pt] plot coordinates {(0.000,0.4780) (1.000,0.4772) (2.000,0.4652) (3.000,0.4357) (4.000,0.3738)};
  \markC at (0.000,0.4780) {};
  \markC at (1.000,0.4772) {};
  \markC at (2.000,0.4652) {};
  \markC at (3.000,0.4357) {};
  \markC at (4.000,0.3738) {};
 \end{scope}
 \node[font=\small] at (7.13cm,-.75cm) {Number of points $n$};
  \draw[cA,line width=1pt] (0cm,4.85cm)--++(.55cm,0); \markA at (0.275cm,4.85cm) {}; \node[anchor=west] at (0.6cm,4.85cm) {Our construction};
  \draw[cB,line width=1pt] (3.4cm,4.85cm)--++(.55cm,0); \markB at (3.675cm,4.85cm) {}; \node[anchor=west] at (4.0cm,4.85cm) {Sobol points};
  \draw[cC,line width=1pt] (6.05cm,4.85cm)--++(.55cm,0); \markC at (6.325cm,4.85cm) {}; \node[anchor=west] at (6.6499999999999995cm,4.85cm) {Exact solution};
  \draw[black!70,densely dotted,line width=.8pt] (9.0cm,4.85cm)--++(.55cm,0); \node[anchor=west] at (9.6cm,4.85cm) {Random draws};
  \fill[black!11] (12.05cm,4.739999999999999cm) rectangle ++(.5cm,.22cm); \draw[black!50,line width=.6pt] (12.05cm,4.96cm)--++(.5cm,0); \node[anchor=west] at (12.6cm,4.85cm) {Lower bound};
\end{tikzpicture}
\caption{Error of the constructions for $d=2$, $8$, $32$ and $128$, as a multiple of the expected error of random draws. Lower is better. The gray shading approximates the region below the lower bound $L_{d,n}$ of Theorem~\ref{thm:finite}. The small jumps for $d=8$ come from this bound, not from the designs. The exact solution of Theorem~\ref{thm:simp} is available for $n\le d+1$. Our construction and the Sobol points are averaged over $32$ random designs.}\label{fig:sobol}
\end{figure}

Three things can be seen. First, the dimension matters as predicted by \eqref{eq:ratio-main}. In the plane the error quickly becomes very small, whereas in dimension $128$ even $4096$ points only reduce it to about a third of that of random draws. Second, no other design could do much better in high dimension. For $d=128$ and $n=4096$, the lower bound shows that at most $17\%$ of the remaining error can still be removed. In low dimension the gap to the bound is larger, and we do not know how much of it is due to the bound. Third, for $n\le d+1$ the exact solution is clearly better than both general methods, so it should be used whenever it exists.

Our construction also has a smaller mean error than the Sobol points throughout the figure. We checked this on a larger set of $97$ pairs $(d,n)$ with $2\le d\le96$ and $64\le n\le2000$, where $n$ need not be a power of two. Our construction had the smaller mean error in $95$ of them, with a median reduction of $7.4\%$. In the other two cases, $n=96$ in dimensions $3$ and $4$, the difference was within two standard errors of zero.

The price is a longer computation. Generating the points took a median of $3.3$ times as long as for Sobol points, measured on an arm64 processor with single-threaded linear algebra. This matters less when many designs are needed. They can share the same digits, and each further design needs only fresh random flips and positions. The median time per design drops from $2.21$ to $0.16$~ms. Given the digits, averages over each design are still unbiased, although the error bound in Theorem~\ref{thm:many} also averages over the choice of the digits.

\subsection{The cost of projecting first}\label{sec:projection}

Consider a Gaussian in $\R^{10{,}000}$ with variances $\lambda_j=j^{-\alpha}$ and $n=100$ points. By Theorem~\ref{thm:span} we only need to search the first $99$ axes. We did this twice. The \emph{full fit} uses the complete distribution, whereas the \emph{projected fit} uses only its projection onto the $99$ axes. Both use one-dimensional quadrature and the best result from the same three starts, and both are evaluated under the complete distribution.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=4.6cm,y=2cm,font=\footnotesize]
  \draw[black!12] (0,-1)--(2,-1); \node[left,inner sep=3pt] at (0,-1) {$0.1$};
  \draw[black!12] (0,0)--(2,0); \node[left,inner sep=3pt] at (0,0) {$1$};
  \draw[black!12] (0,1)--(2,1); \node[left,inner sep=3pt] at (0,1) {$10$};
  \draw[black!70,densely dotted,line width=.8pt] (0,0)--(2,0);
  \node[anchor=south east,inner sep=2pt] at (2,0) {Random draws};
  \draw[black!55] (0,1.65)--(0,-1)--(2,-1);
  \draw[black!55] (0,-1)--++(0,-.06cm) node[below,black,align=center,inner sep=2pt] {$0$\\[1pt]\textcolor{black!60}{$1\%$}};
  \draw[black!55] (0.5,-1)--++(0,-.06cm) node[below,black,align=center,inner sep=2pt] {$0.5$\\[1pt]\textcolor{black!60}{$9\%$}};
  \draw[black!55] (1,-1)--++(0,-.06cm) node[below,black,align=center,inner sep=2pt] {$1$\\[1pt]\textcolor{black!60}{$53\%$}};
  \draw[black!55] (1.5,-1)--++(0,-.06cm) node[below,black,align=center,inner sep=2pt] {$1.5$\\[1pt]\textcolor{black!60}{$93\%$}};
  \draw[black!55] (2,-1)--++(0,-.06cm) node[below,black,align=center,inner sep=2pt] {$2$\\[1pt]\textcolor{black!60}{$99\%$}};
  \node[anchor=east,align=right,inner sep=2pt] at (-.1,-1.27) {Variance decay $\alpha$\\[1pt]\textcolor{black!60}{Variance kept}};
  \node[rotate=90,font=\small] at (-.2,.33) {Relative energy distance $R$};
  \draw[cB,line width=1pt] plot coordinates {(0.000,1.5094) (0.125,1.4713) (0.250,1.4191) (0.375,1.3473) (0.500,1.2487) (0.625,1.1145) (0.750,0.9361) (0.875,0.7086) (1.000,0.4372) (1.125,0.1442) (1.250,-0.1318) (1.375,-0.3465) (1.500,-0.4870) (1.625,-0.5732) (1.750,-0.6297) (1.875,-0.6726) (2.000,-0.7097)};
  \markB at (0.000,1.5094) {};
  \markB at (0.125,1.4713) {};
  \markB at (0.250,1.4191) {};
  \markB at (0.375,1.3473) {};
  \markB at (0.500,1.2487) {};
  \markB at (0.625,1.1145) {};
  \markB at (0.750,0.9361) {};
  \markB at (0.875,0.7086) {};
  \markB at (1.000,0.4372) {};
  \markB at (1.125,0.1442) {};
  \markB at (1.250,-0.1318) {};
  \markB at (1.375,-0.3465) {};
  \markB at (1.500,-0.4870) {};
  \markB at (1.625,-0.5732) {};
  \markB at (1.750,-0.6297) {};
  \markB at (1.875,-0.6726) {};
  \markB at (2.000,-0.7097) {};
  \draw[cC,line width=1pt,densely dashed] plot coordinates {(0.000,-0.3032) (0.125,-0.3031) (0.250,-0.2982) (0.375,-0.2864) (0.500,-0.2711) (0.625,-0.2549) (0.750,-0.2460) (0.875,-0.2565) (1.000,-0.2944) (1.125,-0.3549) (1.250,-0.4251) (1.375,-0.4915) (1.500,-0.5480) (1.625,-0.5963) (1.750,-0.6377) (1.875,-0.6754) (2.000,-0.7106)};
  \markC at (0.000,-0.3032) {};
  \markC at (0.125,-0.3031) {};
  \markC at (0.250,-0.2982) {};
  \markC at (0.375,-0.2864) {};
  \markC at (0.500,-0.2711) {};
  \markC at (0.625,-0.2549) {};
  \markC at (0.750,-0.2460) {};
  \markC at (0.875,-0.2565) {};
  \markC at (1.000,-0.2944) {};
  \markC at (1.125,-0.3549) {};
  \markC at (1.250,-0.4251) {};
  \markC at (1.375,-0.4915) {};
  \markC at (1.500,-0.5480) {};
  \markC at (1.625,-0.5963) {};
  \markC at (1.750,-0.6377) {};
  \markC at (1.875,-0.6754) {};
  \markC at (2.000,-0.7106) {};
  \draw[cA,line width=1pt] plot coordinates {(0.000,-0.3032) (0.125,-0.3049) (0.250,-0.3077) (0.375,-0.3126) (0.500,-0.3207) (0.625,-0.3334) (0.750,-0.3518) (0.875,-0.3768) (1.000,-0.4077) (1.125,-0.4441) (1.250,-0.4839) (1.375,-0.5245) (1.500,-0.5646) (1.625,-0.6036) (1.750,-0.6411) (1.875,-0.6767) (2.000,-0.7111)};
  \markA at (0.000,-0.3032) {};
  \markA at (0.125,-0.3049) {};
  \markA at (0.250,-0.3077) {};
  \markA at (0.375,-0.3126) {};
  \markA at (0.500,-0.3207) {};
  \markA at (0.625,-0.3334) {};
  \markA at (0.750,-0.3518) {};
  \markA at (0.875,-0.3768) {};
  \markA at (1.000,-0.4077) {};
  \markA at (1.125,-0.4441) {};
  \markA at (1.250,-0.4839) {};
  \markA at (1.375,-0.5245) {};
  \markA at (1.500,-0.5646) {};
  \markA at (1.625,-0.6036) {};
  \markA at (1.750,-0.6411) {};
  \markA at (1.875,-0.6767) {};
  \markA at (2.000,-0.7111) {};
  \node[anchor=west] at (.86,.86) {Projected fit};
  \node[anchor=west] at (.3,-.125) {Projected fit, rescaled};
  \node[anchor=east] at (.9,-.5) {Full fit};
\end{tikzpicture}
\caption{Error of $100$ points for a Gaussian in $\R^{10{,}000}$ with variances $j^{-\alpha}$, on a logarithmic scale. Lower is better. The second row below the axis shows how much of the variance lies on the $99$ axes that the points use. The rescaled version multiplies all projected points by the best common factor.}\label{fig:projection}
\end{figure}

Figure~\ref{fig:projection} shows that the projected fit is worse than random draws unless the variances decay quickly. For equal variances ($\alpha=0$) its error is $32$ times that of random draws and $65$ times that of the full fit. At $\alpha=1$ the $99$ axes carry about half of the variance, and the projected fit still loses to random draws. The two fits agree only when these axes carry nearly all the variance.

Most of the loss is a matter of scale, since the projected points lie too close to the center. After rescaling, the projected fit is far better than random draws. For $\alpha=0$ it even coincides with the full fit, because both solutions are regular simplices by Theorem~\ref{thm:simp} and differ only in their radius. For unequal variances the shape is wrong as well, and an excess of up to $32\%$ over the full fit remains.

\subsection{A covariance matrix estimated from images}

Real data are not Gaussian, and their covariance matrix has to be estimated. To see whether the full fit keeps its advantage, we estimated the mean and the covariance matrix of the $60{,}000$ MNIST training images~\citep{lecun1998GradientbasedLearningApplied}. They have $784$ pixels, and the effective rank is $10.3$. We computed all designs for the Gaussian distribution with these parameters and evaluated them both under this model and on the $10{,}000$ test images. For the test images, we estimated $\E\norm{Z-Z'}$ in \eqref{eq:relative-def} by the mean distance between distinct images.

Besides the two fits, we included two designs that need no search. The \emph{leading simplex} is the one of Theorem~\ref{thm:near}. The \emph{covariance-matched simplex} reproduces the covariance matrix in the first $n-1$ principal directions, as in ensemble forecasting~\citep{wang2004WhichBetterEnsemble}. To obtain it, we randomly rotated a regular simplex of radius $\sqrt{n-1}$ and multiplied each coordinate by its standard deviation. Both searches used three Gaussian starts, and the full fit used the leading simplex as an additional start.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[font=\footnotesize]
 \begin{scope}[xshift=0.00cm,x=4.5349cm,y=4.5556cm]
  \draw[black!12] (0,0.2)--(1.3010,0.2);
  \draw[black!12] (0,0.4)--(1.3010,0.4);
  \draw[black!12] (0,0.6)--(1.3010,0.6);
  \draw[black!12] (0,0.8)--(1.3010,0.8);
  \draw[black!55] (0,.9)--(0,0)--(1.3010,0);
  \draw[black!55] (0.0000,0)--++(0,-.06cm) node[below,black,inner sep=1.5pt] {$5$};
  \draw[black!55] (0.3010,0)--++(0,-.06cm) node[below,black,inner sep=1.5pt] {$10$};
  \draw[black!55] (0.6021,0)--++(0,-.06cm) node[below,black,inner sep=1.5pt] {$20$};
  \draw[black!55] (0.7782,0)--++(0,-.06cm) node[below,black,inner sep=1.5pt] {$30$};
  \draw[black!55] (1.0000,0)--++(0,-.06cm) node[below,black,inner sep=1.5pt] {$50$};
  \draw[black!55] (1.3010,0)--++(0,-.06cm) node[below,black,inner sep=1.5pt] {$100$};
  \node[left,inner sep=2pt] at (0,0) {$0$};
  \node[left,inner sep=2pt] at (0,0.2) {$0.2$};
  \node[left,inner sep=2pt] at (0,0.4) {$0.4$};
  \node[left,inner sep=2pt] at (0,0.6) {$0.6$};
  \node[left,inner sep=2pt] at (0,0.8) {$0.8$};
  \node[rotate=90,font=\small] at (-.19,.45) {Relative energy distance $R$};
  \node[font=\small] at (0.6505,.95) {Gaussian model};
  \draw[cD,line width=1pt] plot coordinates {(0.000,0.5911) (0.301,0.5802) (0.602,0.5444) (0.778,0.5054) (1.000,0.4571) (1.301,0.4070)};
  \markD at (0.000,0.5911) {};
  \markD at (0.301,0.5802) {};
  \markD at (0.602,0.5444) {};
  \markD at (0.778,0.5054) {};
  \markD at (1.000,0.4571) {};
  \markD at (1.301,0.4070) {};
  \draw[cB,line width=1pt] plot coordinates {(0.000,0.7349) (0.301,0.7123) (0.602,0.6348) (0.778,0.5662) (1.000,0.4794) (1.301,0.3883)};
  \markB at (0.000,0.7349) {};
  \markB at (0.301,0.7123) {};
  \markB at (0.602,0.6348) {};
  \markB at (0.778,0.5662) {};
  \markB at (1.000,0.4794) {};
  \markB at (1.301,0.3883) {};
  \draw[cC,line width=1pt] plot coordinates {(0.000,0.4178) (0.301,0.4039) (0.602,0.4093) (0.778,0.4291) (1.000,0.4869) (1.301,0.6654)};
  \markC at (0.000,0.4178) {};
  \markC at (0.301,0.4039) {};
  \markC at (0.602,0.4093) {};
  \markC at (0.778,0.4291) {};
  \markC at (1.000,0.4869) {};
  \markC at (1.301,0.6654) {};
  \draw[cA,line width=1pt] plot coordinates {(0.000,0.4170) (0.301,0.3978) (0.602,0.3779) (0.778,0.3656) (1.000,0.3509) (1.301,0.3327)};
  \markA at (0.000,0.4170) {};
  \markA at (0.301,0.3978) {};
  \markA at (0.602,0.3779) {};
  \markA at (0.778,0.3656) {};
  \markA at (1.000,0.3509) {};
  \markA at (1.301,0.3327) {};
 \end{scope}
 \begin{scope}[xshift=6.60cm,x=4.5349cm,y=4.5556cm]
  \draw[black!12] (0,0.2)--(1.3010,0.2);
  \draw[black!12] (0,0.4)--(1.3010,0.4);
  \draw[black!12] (0,0.6)--(1.3010,0.6);
  \draw[black!12] (0,0.8)--(1.3010,0.8);
  \draw[black!55] (0,.9)--(0,0)--(1.3010,0);
  \draw[black!55] (0.0000,0)--++(0,-.06cm) node[below,black,inner sep=1.5pt] {$5$};
  \draw[black!55] (0.3010,0)--++(0,-.06cm) node[below,black,inner sep=1.5pt] {$10$};
  \draw[black!55] (0.6021,0)--++(0,-.06cm) node[below,black,inner sep=1.5pt] {$20$};
  \draw[black!55] (0.7782,0)--++(0,-.06cm) node[below,black,inner sep=1.5pt] {$30$};
  \draw[black!55] (1.0000,0)--++(0,-.06cm) node[below,black,inner sep=1.5pt] {$50$};
  \draw[black!55] (1.3010,0)--++(0,-.06cm) node[below,black,inner sep=1.5pt] {$100$};
  \node[font=\small] at (0.6505,.95) {Test images};
  \draw[cD,line width=1pt] plot coordinates {(0.000,0.5941) (0.301,0.5897) (0.602,0.5650) (0.778,0.5415) (1.000,0.5195) (1.301,0.5398)};
  \markD at (0.000,0.5941) {};
  \markD at (0.301,0.5897) {};
  \markD at (0.602,0.5650) {};
  \markD at (0.778,0.5415) {};
  \markD at (1.000,0.5195) {};
  \markD at (1.301,0.5398) {};
  \draw[cB,line width=1pt] plot coordinates {(0.000,0.7386) (0.301,0.7194) (0.602,0.6536) (0.778,0.5981) (1.000,0.5403) (1.301,0.5188)};
  \markB at (0.000,0.7386) {};
  \markB at (0.301,0.7194) {};
  \markB at (0.602,0.6536) {};
  \markB at (0.778,0.5981) {};
  \markB at (1.000,0.5403) {};
  \markB at (1.301,0.5188) {};
  \draw[cC,line width=1pt] plot coordinates {(0.000,0.4206) (0.301,0.4152) (0.602,0.4382) (0.778,0.4761) (1.000,0.5694) (1.301,0.8346)};
  \markC at (0.000,0.4206) {};
  \markC at (0.301,0.4152) {};
  \markC at (0.602,0.4382) {};
  \markC at (0.778,0.4761) {};
  \markC at (1.000,0.5694) {};
  \markC at (1.301,0.8346) {};
  \draw[cA,line width=1pt] plot coordinates {(0.000,0.4207) (0.301,0.4082) (0.602,0.4023) (0.778,0.4044) (1.000,0.4185) (1.301,0.4681)};
  \markA at (0.000,0.4207) {};
  \markA at (0.301,0.4082) {};
  \markA at (0.602,0.4023) {};
  \markA at (0.778,0.4044) {};
  \markA at (1.000,0.4185) {};
  \markA at (1.301,0.4681) {};
 \end{scope}
 \node[font=\small] at (6.25cm,-.75cm) {Number of points $n$};
  \draw[cA,line width=1pt] (0.2cm,5.0cm)--++(.55cm,0); \markA at (0.47500000000000003cm,5.0cm) {}; \node[anchor=west] at (0.8cm,5.0cm) {Full fit};
  \draw[cB,line width=1pt] (2.35cm,5.0cm)--++(.55cm,0); \markB at (2.625cm,5.0cm) {}; \node[anchor=west] at (2.95cm,5.0cm) {Projected fit};
  \draw[cC,line width=1pt] (5.35cm,5.0cm)--++(.55cm,0); \markC at (5.625cm,5.0cm) {}; \node[anchor=west] at (5.949999999999999cm,5.0cm) {Leading simplex};
  \draw[cD,line width=1pt] (8.7cm,5.0cm)--++(.55cm,0); \markD at (8.975cm,5.0cm) {}; \node[anchor=west] at (9.299999999999999cm,5.0cm) {Covariance-matched simplex};
\end{tikzpicture}
\caption{Error of four designs based on the MNIST covariance matrix, measured under the Gaussian model and on the test images. Lower is better, and random draws have $R=1$ on average. The two simplices are averaged over $20$ random orientations.}\label{fig:mnist}
\end{figure}

Figure~\ref{fig:mnist} shows two regimes. Up to about $n=10$, the effective rank, the leading simplex is within $2\%$ of the full fit without any search. This is the situation in which Theorem~\ref{thm:near} applies best. For larger $n$ the leading simplex deteriorates, because it gives all its directions the same weight although their variances differ more and more. A search is then worthwhile. At $n=100$ the full fit has half the error of the leading simplex under the Gaussian model.

On the test images the picture is the same, although the designs only know the mean and the covariance matrix. The full fit had the smallest error for every $n\ge10$, and for $n=5$ it agreed with the leading simplex. Its error remained below half of that of random draws. As $n$ grows, however, the gain becomes smaller than under the Gaussian model, since finer details of the images matter more.

\section{Discussion}\label{sec:discussion}

For the standard Gaussian distribution, good support points do not require a search over all coordinates. Up to $d+1$ points, the solution is a regular simplex, and only its radius has to be computed. Beyond that, the construction of Section~\ref{sec:bounds} produces points in time proportional to the size of the output, and its expected error is within a constant factor of the optimum for equal weights. The lower bound in Theorem~\ref{thm:finite} helps to decide whether a given design is worth improving. If the two values are close, little can be gained. If they are far apart, the question stays open, because the bound itself may be loose.

With unequal variances, the points should be sought in the leading principal directions but fitted to the full distribution. It is open whether the guarantee for many points extends to this case. The exact solution for $n>d+1$ is also unknown in general, even for the standard Gaussian.

\section*{Formal verification}

The supplementary Lean~4 proofs cover all theorems and numbered propositions and Corollaries~\ref{cor:threshold} and~\ref{cor:beta}. Theorems~\ref{thm:simp}, \ref{thm:span} and~\ref{thm:near} are checked for the stated Gaussian, ball, sphere and Student families in principal coordinates, and Theorem~\ref{thm:many} for every rule that selects the digits from the admissible candidates. The running time in Theorem~\ref{thm:many}, the supplementary implementations and the experiments are not part of the verification.

\section*{Contributions and use of artificial intelligence}

Yunqin Zhu formulated the research question and directed the study, including the development of fast constructions with guarantees for arbitrary dimensions and point counts. OpenAI Codex was used extensively to develop mathematical arguments, write and check proofs, implement numerical experiments and draft and revise the manuscript. Anthropic Claude was used to help formalize the proofs in Lean and to polish the manuscript.

\appendix
\pagestyle{proofs}

\clearpage
\renewcommand{\contentsname}{Contents of the appendices}
\addtocontents{toc}{\protect\setcounter{tocdepth}{2}}
\tableofcontents
\clearpage

\proofsection{The mean distance to the target}{Lemma}{lem:field}\label{sec:field}

Every proof about unequal variances or few points starts from the mean distance $V(x)=\E\norm{x-Z}$. We write it as a one-dimensional integral and show how it depends on the position of $x$ relative to the principal axes. For $v>0$ and $q\ge0$, write
\[
 b_x(v)=\sum_{j=1}^d\frac{x_j^2}{v+\lambda_j},\qquad
 p(v)=\prod_{j=1}^d\sqrt{\frac v{v+\lambda_j}},\qquad
 H(q)=\E\bigl[|Y_1|\,\one\{Y_1^2>q\}\bigr].
\]

\begin{lem}[Mean distance]\label{lem:field}
\textup{(i)} For every $x\in\R^d$,
\begin{equation}\label{eq:rep}
 V(x)=\frac12\int_0^\infty\bigl[H(0)-p(v)\,H(b_x(v))\bigr]\frac{\mathrm dv}{\sqrt v} .
\end{equation}
If $b_x(v)<b_y(v)$ for all $v>0$, then $V(x)<V(y)$.

\textup{(ii)} The function $V$ is differentiable. For every $x$ there is a positive function $a_x$ on the set of eigenvalues of $\Sigma$ such that, for all $j$ and all eigenvalues $s,t$,
\begin{equation}\label{eq:order}
 \partial_j V(x)=a_x(\lambda_j)x_j,\qquad
 s>t\ \Longrightarrow\ 0<a_x(s)<a_x(t).
\end{equation}
\end{lem}

Moving a squared coordinate to a longer axis increases its denominator $v+\lambda_j$, decreasing $b_x(v)$. The gradient obeys the same ordering.

\begin{proof}
\textup{(i)} To express $V(x)=\E\norm{x-Z}$ in terms of $b_x$, project onto an independent standard Gaussian vector $G$. Since $G^\top z\sim N(0,\norm z^2)$, we have $\norm z=\sqrt{\pi/2}\,\E|G^\top z|$.
Conditional on $G$, rotational invariance gives $G^\top Z\overset{\rm law}=\norm{\Sigma^{1/2}G}\,Y_1$. Averaging over the sign of $Y_1$ and using $(|a+b|+|a-b|)/2=\max(|a|,|b|)$ yields
\begin{equation}\label{eq:profile}
 V(x)=\E \Psi(x,|Y_1|),\qquad
 \Psi(x,t)=\sqrt{\frac\pi2}\;\E\max\bigl(|G^\top x|,\,t\norm{\Sigma^{1/2}G}\bigr)\qquad(t\ge0) .
\end{equation}
The function $\Psi$ is continuous in $t$, grows at most linearly and does not depend on the law of $Y$. The same projection identity gives
\begin{equation}\label{eq:lipschitz}
 |\Psi(x,t)-\Psi(y,t)|\le\norm{x-y} .
\end{equation}

We claim that, for $t>0$,
\begin{equation}\label{eq:K}
 \Psi(x,t)=\frac t2\int_0^\infty\bigl[1-p(v)\,\one\{b_x(v)<t^2\}\bigr]\frac{\mathrm dv}{\sqrt v} .
\end{equation}
Taking $t=|Y_1|$ and expectations then gives \eqref{eq:rep}. To prove the claim, we compute $V$ for Gaussian $Y$ with covariance $\sigma^2I$. For $\xi>0$, integration by parts gives
\begin{equation}\label{eq:root}
 \int_0^\infty(1-e^{-s\xi/2})s^{-3/2}\dd s=\xi\int_0^\infty s^{-1/2}e^{-s\xi/2}\dd s=\sqrt{2\pi\xi} .
\end{equation}
Set $\xi=\norm z^2$ and substitute $s=1/v$. The resulting identity holds also at $z=0$,
\begin{equation}\label{eq:mixture}
 \norm z=\frac1{\sqrt{2\pi}}\int_0^\infty\bigl(1-e^{-\norm z^2/(2v)}\bigr)\frac{\mathrm dv}{\sqrt v} .
\end{equation}
For $Z_j\sim N(0,\sigma^2\lambda_j)$, completing the square in the Gaussian integral gives
\[
 \E e^{-(x_j-Z_j)^2/(2\sigma^2 v)}
 =\sqrt{\frac v{v+\lambda_j}}\exp\!\left(-\frac{x_j^2}{2\sigma^2(v+\lambda_j)}\right).
\]
This also holds for $\lambda_j=0$, when $Z_j=0$. Multiply over the independent coordinates and substitute $\sigma^2v$ for $v$ in \eqref{eq:mixture} to get
\[
 \E\norm{x-Z}=\frac\sigma{\sqrt{2\pi}}\int_0^\infty\bigl[1-p(v)e^{-b_x(v)/(2\sigma^2)}\bigr]\frac{\mathrm dv}{\sqrt v} .
\]

By \eqref{eq:profile}, the left side is the mean of $\Psi(x,|Y_1|)$. The right side of \eqref{eq:K} has the same mean, because
\[
 \E\bigl[|Y_1|\,\one\{Y_1^2>b\}\bigr]=\frac2{\sqrt{2\pi}\,\sigma}\int_{\sqrt b}^\infty te^{-t^2/(2\sigma^2)}\dd t=\frac{2\sigma}{\sqrt{2\pi}}\,e^{-b/(2\sigma^2)}\qquad(b\ge0) .
\]
Let $\Delta(t)$ be the difference of the two sides of \eqref{eq:K}. We have shown that
\[
 \int_0^\infty\Delta(t)e^{-t^2/(2\sigma^2)}\dd t=0\qquad(\sigma>0) .
\]
In the variable $t^2$ this is a Laplace transform that vanishes identically, so $\Delta=0$ almost everywhere. Both sides of \eqref{eq:K} are continuous in $t>0$. For the right side this follows by dominated convergence, since $b_x$ is strictly decreasing if $x\ne0$ and takes the value $t^2$ at most once. Hence $\Delta=0$ for every $t>0$.

If $b_x(v)<b_y(v)$ for all $v>0$, then $H(b_x(v))\ge H(b_y(v))$ since $H$ is nonincreasing. Both arguments tend to zero. Thus \eqref{eq:rep} gives $V(x)<V(y)$ if $|Y_1|$ assigns positive probability to every nonempty open interval in $(0,\varepsilon)$ for some $\varepsilon>0$. This holds directly for $d=1$. For $d\ge2$, write $Y=TU$ with $U$ uniform on the sphere and independent of $T>0$. Conditional on $T$, $Y_1$ has a positive density on $(-T,T)$ by Appendix~\ref{sec:formulas}. This also shows that $|Y_1|$ has no atoms.

\textup{(ii)} We now show that $\partial_j V(x)=a_x(\lambda_j)x_j$ with $a_x$ positive and strictly decreasing. Let $v_x(t)$ be the solution $v>0$ of $b_x(v)=t^2$ if it exists, and zero otherwise. Then $b_x(v)<t^2$ holds exactly for $v>v_x(t)$. Subtracting \eqref{eq:K} at the origin gives
\begin{equation}\label{eq:increment}
 \Psi(x,t)-\Psi(0,t)=\frac t2\int_0^{v_x(t)}p(v)\frac{\mathrm dv}{\sqrt v} .
\end{equation}
Write $b_x(0)$ for the limit of $b_x(v)$ as $v\downarrow0$, which may be infinite. We differentiate \eqref{eq:increment} at a fixed $x$ for every $t>0$ with $t^2\ne b_x(0)$.

If $t^2<b_x(0)$, then $v=v_x(t)$ is positive and $\sum_kx_k^2/(v+\lambda_k)=t^2$. By the implicit function theorem $v_x(t)$ is differentiable in $x$, with
\[
 \frac{2x_j}{v+\lambda_j}=S_x(v)\,\partial_jv,\qquad S_x(v)=\sum_{k=1}^d\frac{x_k^2}{(v+\lambda_k)^2} .
\]
Differentiating \eqref{eq:increment}, we obtain
\[
 \partial_j\Psi(x,t)=\frac t2\,\frac{p(v)}{\sqrt v}\,\partial_jv
 =x_j\,\frac{t\,p(v)}{\sqrt v\,(v+\lambda_j)\,S_x(v)}\qquad\text{at }v=v_x(t) .
\]

If $t^2>b_x(0)$, then the gradient of $\Psi(\cdot,t)$ at $x$ is zero. For positive definite $\Sigma$ this holds because $v_y(t)=0$ for all $y$ near $x$. If some eigenvalues are zero, then $x$ has no component in the null space of $\Sigma$, since $b_x(0)$ is finite. For $y$ near $x$, the coordinates outside the null space contribute at most $(t^2+b_x(0))/2$ to $b_y(v)$, and those in the null space contribute at most $\norm{y-x}^2/v$. At $v=v_y(t)>0$ the sum is $t^2$, and hence
\[
 v_y(t)\le\frac{2\norm{y-x}^2}{t^2-b_x(0)} .
\]
Since $\lambda_1=1$ gives $p(v)\le\sqrt v$, the right side of \eqref{eq:increment} at $y$ is at most $t\,v_y(t)/2$, which is of order $\norm{y-x}^2$.

By \eqref{eq:lipschitz} the difference quotients of $\Psi$ in $x$ are bounded by one, and $\Pr(Y_1^2=b_x(0))=0$ because $|Y_1|$ has no atoms. Dominated convergence therefore shows that $V$ is differentiable, and that its gradient is the mean of the gradient of $\Psi(\cdot,t)$ at $t=|Y_1|$. For $x\ne0$ this gives $\partial_jV(x)=a_x(\lambda_j)x_j$ with
\[
 a_x(s)=\E\left[\one\{Y_1^2<b_x(0)\}\,\frac{|Y_1|\,p(v)}{\sqrt v\,(v+s)\,S_x(v)}\right],\qquad v=v_x(|Y_1|) .
\]
The eigenvalue enters only through the factor $1/(v+s)$, which is strictly decreasing in $s$. The other factors are positive, and $\Pr(Y_1^2<b_x(0))>0$ by the strict monotonicity argument above. This proves \eqref{eq:order} whenever $a_x$ is finite.

If $x_j\ne0$, then $a_x(\lambda_j)=\partial_jV(x)/x_j$ is finite. It follows that $a_x(s)$ is finite for every $s>0$, because $(v+\lambda_j)/(v+s)$ is bounded in $v$. The value $a_x(0)$ can be infinite only if $x$ has no component in the null space of $\Sigma$. It is then multiplied only by zero coordinates in \eqref{eq:order}, and we replace it by any number larger than the coefficients for the positive eigenvalues. For $x=0$ the gradient is zero, and we may take $a_0(s)=1/(1+s)$.
\end{proof}

\proofsection{Optimality of the regular simplex}{Theorem}{thm:simp}\label{sec:squares}

We prove $J(Q)\ge J_0=2g(\ropt)-2\rho_n\ropt$ and identify all cases of equality. Adding the same coordinate to every point preserves pairwise distances. We choose its height so that the distance to the origin, plus a constant, bounds $V$ from below.

\subsection{An inequality for simplices}

\begin{prop}[Simplex inequality]\label{prop:simplex}
Let $y_1,\ldots,y_n$ be points on a hyperplane at distance $h>0$ from the origin, and let $w_1,\ldots,w_n$ be nonnegative weights with sum one. Then
\begin{equation}\label{eq:simplex}
 2\sum_iw_i\norm{y_i}-\sum_{i,j}w_iw_j\norm{y_i-y_j}\ \ge\ h\sqrt{\frac{2(n+1)}n} .
\end{equation}
Equality holds if and only if $w_i=1/n$ for every $i$ and the points $0,y_1,\ldots,y_n$ are the vertices of a regular simplex with edge length $h\sqrt{2n/(n+1)}$.
\end{prop}

The left side is the energy distance to a unit mass at the origin. At equality, the origin plays the role of the extra vertex in Figure~\ref{fig:simplices}.

\begin{proof}
Rescale so that $h^2=(n+1)/(2n)$ and write $y_i=(x_i,h)$ in suitable coordinates. We must show that the left side $E$ of \eqref{eq:simplex} is at least $1+1/n$. Set
\[
 a_i=\norm{y_i},\qquad d_{ij}=\norm{x_i-x_j},\qquad
 \ell_{ij}=a_i+a_j-1\ge 2h-1>0.
\]
The identity $2\ell(\ell-d)=\ell^2-d^2+(\ell-d)^2$ separates a sum of inner products from an error that vanishes on the edges of a regular simplex. Indeed, with $z_i=(x_i,a_i-1,1/\sqrt{2n})$,
\[
 \ell_{ij}^2-d_{ij}^2=2\ip{z_i}{z_j},
 \qquad \ell_{ij}^{-1}=\int_0^1 u^{a_i-1}u^{a_j-1}\dd u .
\]
Since $E-1=\sum_{i,j}w_iw_j(\ell_{ij}-d_{ij})$, we can sum the identity over all pairs. Keep the diagonal errors and the last coordinate of the squared norm. Apply $s^2\ge2s-1$ to $s=\sum_iw_i u^{a_i-1}$ to obtain
\[
\begin{aligned}
 2(E-1)
 &=2\int_0^1\Big\|\sum_i w_i u^{a_i-1}z_i\Big\|^2\dd u
   +\sum_{i,j} w_iw_j\frac{(\ell_{ij}-d_{ij})^2}{\ell_{ij}}\\
 &\ge \frac1n\left(2\sum_i\frac{w_i}{a_i}-1\right)
       +\sum_i w_i^2(2a_i-1)\\
 &=\frac2n+\sum_i
 \frac{(2a_i-1)(w_i-1/n)^2+((2a_i-1)w_i-1/n)^2}{2a_i}.
\end{aligned}
\]
The last identity uses $\sum_iw_i=1$. Thus $E\ge1+1/n$. Equality forces $w_i=1/n$ and $a_i=1$, then $d_{ij}=\ell_{ij}=1$ for $i\ne j$ by the discarded errors. Conversely, these values give $E=2-(1-1/n)$.
\end{proof}

\subsection{Proof of the theorem}

As in Figure~\ref{fig:simplices}, let $L=\ropt/\rho_n$. The distance to the auxiliary vertex at height $h>0$ is
\[
 g_h(r)=\sqrt{r^2+h^2},\qquad h^2=L^2-\ropt^2=L^2\frac{n+1}{2n}.
\]
At $\ropt$, we have $g_h(\ropt)=L$ and matching slopes $g_h'(\ropt)=\ropt/L=\rho_n=g'(\ropt)$.

\begin{lem}[Radius and tangent bound]\label{lem:radius}
Let $Y$ be as in Theorem~\ref{thm:simp}, let $n\ge2$ and let $\Sigma$ satisfy the assumptions of Section~\ref{sec:results}. Then \eqref{eq:parameters} has a unique positive solution, and
\begin{equation}\label{eq:contact}
 g(r)-g(\ropt)\ge g_h(r)-g_h(\ropt)\qquad(r\ge0).
\end{equation}
\end{lem}

Appendix~\ref{sec:axis} proves the lemma by comparing the derivatives on either side of $\ropt$.

\begin{proof}[Proof of Theorem~\ref{thm:simp}]
We first minimize $V$ at each fixed radius. Since $\lambda_j\le1$, we have $b_x(v)\ge\norm x^2/(v+1)=b_{\norm x e_1}(v)$ for $v>0$, strictly unless $x\in\eone$. Lemma~\ref{lem:field}(i) gives
\[
 V(x)\ge g(\norm x),\qquad V(x)=g(\norm x)\ \Longleftrightarrow\ x\in\eone .
\]
Lifting each point to $y_i=(x_i,h)$ preserves all pairwise distances. Since $\norm{y_i}=g_h(\norm{x_i})$, \eqref{eq:contact} gives $V(x_i)\ge g(\ropt)-L+\norm{y_i}$. Applying Proposition~\ref{prop:simplex} yields
\begin{equation}\label{eq:lower}
\begin{aligned}
 J(Q)&\ge2[g(\ropt)-L]+2\sum_iw_i\norm{y_i}-\sum_{i,j}w_iw_j\norm{y_i-y_j}\\
 &\ge2[g(\ropt)-L]+L(1+1/n)=2g(\ropt)-2\rho_n\ropt=J_0 .
\end{aligned}
\end{equation}
This bound allows zero weights and holds for every $n\ge2$. Equality forces
\[
 w_i=1/n,\quad x_i\in\eone,\quad \norm{x_i}^2=L^2-h^2=\ropt^2,\quad
 \norm{x_i-x_j}=L\quad(i\ne j).
\]
Thus $\norm{\sum_i x_i}^2=n^2\ropt^2-\binom n2 L^2=0$. Conversely, a centered regular simplex of radius $\ropt$ in $\eone$ with equal weights attains both bounds. It exists exactly when $n-1\le\dim\eone$.
\end{proof}

\subsection{The optimal radius and the tangent bound}\label{sec:axis}

To prove Lemma~\ref{lem:radius}, we compare the slopes of $g$ and $g_h$ using the density $f$ of $Y_1$. We use the parameter $D$ of Corollary~\ref{cor:beta}, with $D=d$ for the sphere and $D=d+2$ for the ball. The circle ($D=2$) needs a separate argument. For $u\ge0$ define
\[
 \kappa(u)=\prod_{j=2}^d\sqrt{\frac{1-u^2}{1-(1-\lambda_j)u^2}}\quad(u<1),\qquad \kappa(u)=0\quad(u\ge1),
\]
and
\[
 \kappa_h(u)=
 \begin{cases}
 e^{-h^2u^2/2} & \text{if $Y$ is Gaussian},\\
 (1-h^2u^2/\nu)^{(\nu-2)/2}\ \text{if }h^2u^2<\nu,\ \text{else }0 & \text{for Student $t$},\\
 (1+h^2u^2)^{-D/2} & \text{for the beta marginal or the circle}.
 \end{cases}
\]

\begin{lem}[Integral formulas]\label{lem:integral}
\textup{(i)} The function $g$ is continuously differentiable on $(0,\infty)$, and for $r>0$
\begin{align}
 \frac{g'(r)}r&=2\int_0^\infty f(ru)\kappa(u)\dd u=\frac1r\,\E\,\kappa\!\left(\frac{|Y_1|}r\right),\label{eq:projection}\\
 \frac{g_h'(r)}r&=2\int_0^\infty f(ru)\kappa_h(u)\dd u .\label{eq:slope}
\end{align}

\textup{(ii)} Suppose that $g'(r_0)=g_h'(r_0)$ for some $r_0>0$. Then either $\kappa=\kappa_h$ almost everywhere, or there is a point $u_0$ with $f(r_0u_0)>0$ such that $\kappa\ge\kappa_h$ on $(0,u_0)$ and $\kappa\le\kappa_h$ on $(u_0,\infty)$.
\end{lem}

Appendix~\ref{sec:formulas} proves the lemma. To compare the slopes using $\kappa-\kappa_h$, we use a special case of the variation diminishing property~\citep{karlin1968TotalPositivity}.

\begin{lem}[Single crossing]\label{lem:crossing}
Suppose that $f\ge0$ satisfies, for $0<q<r$ and $0<v<u$,
\begin{equation}\label{eq:mlr}
 f(ru)f(qv)\le f(qu)f(rv) .
\end{equation}
Let $\varphi$ be nonnegative on $(0,u_0)$ and nonpositive on $(u_0,\infty)$, let $f(r_0u_0)>0$, and suppose that $\int_0^\infty f(ru)\varphi(u)\dd u$ converges for every $r>0$ and is zero for $r=r_0$. Then this integral is nonnegative for $r>r_0$ and nonpositive for $r<r_0$.
\end{lem}

\begin{proof}
Let $c=f(ru_0)/f(r_0u_0)$. Since the integral vanishes at $r_0$,
\[
 \int_0^\infty f(ru)\varphi(u)\dd u=\int_0^\infty\bigl[f(ru)-c\,f(r_0u)\bigr]\varphi(u)\dd u .
\]
If $r>r_0$, then \eqref{eq:mlr} shows that the bracket is nonnegative for $u<u_0$ and nonpositive for $u>u_0$, so the integrand is nonnegative. If $r<r_0$, the signs of the bracket are reversed.
\end{proof}

Condition \eqref{eq:mlr} says that the family of densities proportional to $f(ru)$ has monotone likelihood ratios in $u$. It holds for the Gaussian density. For the $t$ distribution,
\[
 \frac{f(ru)}{f(qu)}=\left(\frac{1+q^2u^2/\nu}{1+r^2u^2/\nu}\right)^{(\nu+1)/2}
\]
is decreasing in $u$ for $q<r$, which is \eqref{eq:mlr}. For the beta marginal and the circle, $f(t)$ is proportional to $(1-t^2)^{(D-3)/2}$ on $|t|<1$ and vanishes elsewhere, by Appendix~\ref{sec:formulas}. If $D\ge3$, then \eqref{eq:mlr} follows from
\[
 (1-q^2u^2)(1-r^2v^2)-(1-r^2u^2)(1-q^2v^2)=(r^2-q^2)(u^2-v^2)\ge0 .
\]

\begin{proof}[Proof of Lemma~\ref{lem:radius}]
By \eqref{eq:projection}, $g'(r)=\E\kappa(|Y_1|/r)$ increases from zero to one. Indeed, $\kappa$ vanishes on $[1,\infty)$ and $\kappa(0)=1$. If some $\lambda_j>0$ for $j>1$, then $\kappa$ decreases strictly on $(0,1)$, and $|Y_1|$ has positive mass arbitrarily close to zero. Otherwise $g'(r)=\Pr(|Y_1|<r)$. In either case $g'$ increases strictly until it reaches one. Hence $g'(\ropt)=\rho_n\in(0,1)$ has a unique solution. Increasing any $\lambda_j$ with $j>1$ lowers $\kappa$ on $(0,1)$, so it increases $\ropt$.

Now $g_h(\ropt)=L$ and $g_h'(\ropt)=\ropt/L=\rho_n$. Subtracting \eqref{eq:slope} from \eqref{eq:projection} gives
\[
 \frac{g'(r)-g_h'(r)}{2r}
 =\int_0^\infty f(ru)[\kappa(u)-\kappa_h(u)]\dd u .
\]
The integral vanishes at $\ropt$. By Lemmas~\ref{lem:integral}(ii) and~\ref{lem:crossing} it is nonpositive below $\ropt$ and nonnegative above it whenever \eqref{eq:mlr} holds. For the circle, where \eqref{eq:mlr} fails, Appendix~\ref{sec:circle} gives the same signs directly. Thus $g-g_h$ is minimized at $\ropt$, proving \eqref{eq:contact} including $r=0$ by continuity.
\end{proof}

\subsection{Integral formulas for the two derivatives}\label{sec:formulas}

\begin{proof}[Proof of Lemma~\ref{lem:integral}]
\textup{(i)} We derive the formula for $g'$ first. For $x=re_1$ we have $b_x(v)=r^2/(1+v)$, and $Y_1^2>b_x(v)$ holds exactly when $v>r^2/Y_1^2-1$. Subtracting \eqref{eq:rep} at the origin from \eqref{eq:rep} at $re_1$ and exchanging expectation and integral, we obtain
\[
 g(r)-g(0)=\frac12\int_0^\infty p(v)\bigl[H(0)-H(b_x(v))\bigr]\frac{\mathrm dv}{\sqrt v}
 =\E\left[\frac{|Y_1|}2\int_0^{(r^2/Y_1^2-1)_+}p(v)\frac{\mathrm dv}{\sqrt v}\right] .
\]
We substitute $v=q^2/Y_1^2-1$ with $|Y_1|<q<r$ and write $u=|Y_1|/q$. Then $v=(1-u^2)/u^2$, and the factors of the integrand become
\[
 \frac{|Y_1|}2\,\frac{\mathrm dv}{\sqrt v}=\frac{\mathrm dq}{\sqrt{1-u^2}},\qquad
 p(v)=\sqrt{1-u^2}\,\prod_{j=2}^d\sqrt{\frac{1-u^2}{1-(1-\lambda_j)u^2}} .
\]
Here we used $v/(v+\lambda_j)=(1-u^2)/(1-(1-\lambda_j)u^2)$. The factors $\sqrt{1-u^2}$ cancel, which leaves
\[
 g(r)-g(0)=\int_0^r\E\,\kappa\!\left(\frac{|Y_1|}q\right)\dd q .
\]
The function $\kappa$ is bounded by one and continuous except possibly at one, and $Y_1$ has the density $f$. By dominated convergence, $\E\kappa(|Y_1|/q)$ is therefore continuous in $q>0$, and it is the derivative of $g$. Writing the expectation as an integral over $t=ru$ gives \eqref{eq:projection}.

To evaluate \eqref{eq:slope}, use the one-dimensional marginal density $f$. For a uniform direction in $\R^D$, slicing the sphere at height $t$ gives a factor $(1-t^2)^{(D-2)/2}$ from area and $(1-t^2)^{-1/2}$ from inclination. This gives the beta density above. The Student marginal has density proportional to $(1+t^2/\nu)^{-(\nu+1)/2}$.

A single change of variables handles both densities. Write $f(t)\propto(1-at^2)^b$ where $1-at^2>0$, with $(a,b)=(1,(D-3)/2)$ or $(-1/\nu,-(\nu+1)/2)$. Then
\[
 v=\frac{u}{\sqrt{1+ah^2u^2}},\qquad
 \dd v=\frac{\dd u}{(1+ah^2u^2)^{3/2}},\qquad
 1-a g_h(r)^2v^2=\frac{1-ar^2u^2}{1+ah^2u^2}.
\]
Thus $f(ru)\kappa_h(u)\dd u=f(g_h(r)v)\dd v$ on the common support. For the beta density, $u=1/r$ maps to $v=1/g_h(r)$, and for Student $t$ the endpoint $u=\sqrt{\nu}/h$ maps to infinity. For the Gaussian the same identity holds with $v=u$. In every case the integral in \eqref{eq:slope} is $1/g_h(r)=g_h'(r)/r$.

\textup{(ii)} We show that $\kappa-\kappa_h$ changes sign at most once, from positive to negative. Where both kernels are positive, put
\[
 \ell(s)=\ln\kappa(\sqrt s)-\ln\kappa_h(\sqrt s),\qquad \mu_j=1-\lambda_j .
\]
Consider first the Gaussian and beta densities. For $0\le s<1$, $2\ln\kappa(\sqrt s)$ is the sum of $\ln(1-s)-\ln(1-\mu_js)$ over $j\ge2$. Each term has second derivative
\begin{equation}\label{eq:second}
 -\frac1{(1-s)^2}+\frac{\mu_j^2}{(1-\mu_js)^2}\le0 ,
\end{equation}
with strict inequality if $\lambda_j>0$. Also, $-\ln\kappa_h(\sqrt s)$ is $h^2s/2$ for the Gaussian and $(D/2)\ln(1+h^2s)$ for the beta density. Thus $\ell$ is concave with $\ell(0)=0$, strictly so except for a rank-one Gaussian, where $\ell(s)=h^2s/2$. Hence $\ell$ can change sign only once, from positive to negative, and cannot vanish on an interval. The same sign rule holds for $\kappa-\kappa_h$ since $\kappa=0<\kappa_h$ on $[1,\infty)$. If the slopes agree at $r_0$, then $\int_0^\infty f(r_0u)[\kappa(u)-\kappa_h(u)]\dd u=0$, so the difference takes both signs where $f(r_0u)>0$. This gives the required $u_0$.

For Student $t$, put $c=h^2/\nu$ and suppose the slopes agree at $r_0$. Since $f>0$, the same integral can vanish only if $\kappa-\kappa_h$ takes both signs or vanishes almost everywhere.

If $c\ge1$, then for $0\le s<1/c$
\[
 \kappa_h(\sqrt s)=(1-cs)^{(\nu-2)/2}\le(1-s)^{(\nu-2)/2}\le(1-s)^{(d-1)/2}\le\kappa(\sqrt s) ,
\]
where the second inequality uses $\nu\ge d+1$. For $s\ge1/c$ we have $\kappa_h(\sqrt s)=0$. The difference is therefore nonnegative, and so $\kappa=\kappa_h$ almost everywhere.

Now let $c<1$. On $[1,1/\sqrt c)$ we have $\kappa=0<\kappa_h$, and beyond this interval both functions vanish. It remains to study $\ell$ on $[0,1)$, where
\[
 2\ell(s)=\sum_{j=2}^d\bigl[\ln(1-s)-\ln(1-\mu_js)\bigr]-(\nu-2)\ln(1-cs) .
\]
By \eqref{eq:second},
\begin{equation}\label{eq:hsecond}
 2(1-cs)^2\ell''(s)=(\nu-2)c^2-\sum_{j=2}^d\left[\left(\frac{1-cs}{1-s}\right)^2-\left(\frac{\mu_j(1-cs)}{1-\mu_js}\right)^2\right] .
\end{equation}
We claim that each bracket is nondecreasing in $s$. For $0\le\mu\le1$,
\[
 \frac{\mathrm d}{\mathrm ds}\left(\frac{\mu(1-cs)}{1-\mu s}\right)^2=\frac{2\mu^2(\mu-c)(1-cs)}{(1-\mu s)^3} .
\]
This is at most zero for $\mu\le c$ and increasing in $\mu$ for $\mu\ge c$, so its largest value over $0\le\mu\le1$ is attained at $\mu=1$. This proves the claim. By \eqref{eq:hsecond}, $\ell''$ changes sign at most once, from positive to negative.

Suppose first that $\ell'(0)\ge0$. Then $\ell$ is nonnegative and nondecreasing as long as it is convex, and concave afterward. It changes sign at most once, from positive to negative. Suppose now that $\ell'(0)<0$, that is, $(\nu-2)c<\sum_{j\ge2}\lambda_j$. Since $c<1$ and $1-\mu_j^2=\lambda_j(2-\lambda_j)\ge\lambda_j$,
\[
 2\ell''(0)=(\nu-2)c^2-\sum_{j=2}^d(1-\mu_j^2)\le(\nu-2)c-\sum_{j=2}^d\lambda_j<0 .
\]
Then $\ell$ is concave and negative on $(0,1)$. In either case $\kappa-\kappa_h$ changes sign at most once, from positive to negative. It is negative on $[1,1/\sqrt c)$, so it must also take positive values.
\end{proof}

\subsection{The circle}\label{sec:circle}

\begin{proof}[Proof of Lemma~\ref{lem:radius} for $D=2$]
For the uniform circle, we still need $g'\le g_h'$ below $\ropt$ and $g'\ge g_h'$ above it. Since the slopes agree at $\ropt$, it suffices to show
\[
 0<a<b,\quad g'(a)\ge g_h'(a)\quad\Longrightarrow\quad g'(b)>g_h'(b).
\]
We prove this on each side of $1$. If $a<1<b$, apply the implication twice, first at $1$ and then at $b$.

Let $0<r\le1$. Since $\kappa$ vanishes on $[1,\infty)$, only values $ru<1$ enter the integral in \eqref{eq:projection}. The density $f$ is increasing on $(0,1)$, so $g'(r)/r$ is nondecreasing on $(0,1]$. On the other hand, $g_h'(r)/r=1/\sqrt{r^2+h^2}$ is strictly decreasing. If $g'\ge g_h'$ at one radius in $(0,1]$, then $g'>g_h'$ at every larger radius in this interval.

For $r\ge1$ we compare $r^2(1-g'(r)^2)$ with $r^2(1-g_h'(r)^2)=h^2r^2/(r^2+h^2)$. The latter is strictly increasing in $r$. It is therefore enough to show that the former is nonincreasing. Fix $1\le a\le b$. Let $x=|Y_1|<1$ and write $k_r=\kappa(x/r)$, so that $g'(r)=\E k_r$. For $d=2$ the product in \eqref{eq:projection} has a single factor, and
\[
 k_r^2=\frac{1-x^2/r^2}{1-(1-\lambda_2)x^2/r^2},\qquad
 r^2(1-k_r^2)=\frac{\lambda_2x^2}{1-(1-\lambda_2)x^2/r^2}\qquad(r\ge1) .
\]
The last expression is nonincreasing in $r$. Comparing its values at $a$ and $b$ gives, for every value of $x$,
\begin{equation}\label{eq:kappa}
 b^2k_b^2\ge b^2-a^2+a^2k_a^2 .
\end{equation}
We need the same inequality with $k_a$ and $k_b$ replaced by their means. Recall that $\E k_a=g'(a)$, and put $c=\sqrt{b^2-a^2+a^2g'(a)^2}>0$. The Cauchy--Schwarz inequality for the vectors $(\sqrt{b^2-a^2},ak_a)$ and $(\sqrt{b^2-a^2},a\,g'(a))$, together with \eqref{eq:kappa}, gives
\[
 c\,b\,k_b\ \ge\ c\,\sqrt{b^2-a^2+a^2k_a^2}\ \ge\ b^2-a^2+a^2k_a\,g'(a) .
\]
We now take expectations. The left side becomes $c\,b\,g'(b)$, and the right side becomes $b^2-a^2+a^2g'(a)^2=c^2$. Dividing by $c$ and squaring, we obtain
\[
 b^2g'(b)^2\ge c^2=b^2-a^2+a^2g'(a)^2 .
\]
This is equivalent to $b^2(1-g'(b)^2)\le a^2(1-g'(a)^2)$, as required.
\end{proof}

\proofsection{Lower bounds for weighted designs}{Theorem}{thm:finite}\label{sec:finiteproof}

We prove $R(Q)\ge L_{d,n}$ for every design on at most $n$ points, with arbitrary weights. Both bounds in \eqref{eq:finite} follow from one integral. Its tail gives the second bound. Separating radii from directions gives the first.

\subsection{The constants}

For the first coordinate $T$ of a uniform direction, write $\beta_j=\E T^j$. Odd moments vanish and $\beta_{2j}=\prod_{i=1}^j(2i-1)/(d+2i-2)$ by the beta integral. Write
\[
 1-\sqrt{1-t}=\sum_{j\ge1}c_j t^j,\qquad
 \phi_l(t)=\sum_{j\ge l}c_jt^j,\qquad \tau_l=\phi_l(1).
\]
The binomial series and the beta integral give
\[
 c_j=\frac{\Gamma(j-1/2)}{2\sqrt\pi\,j!},\qquad
 \phi_l(t)=\frac{t^l}{\pi}\int_0^1
 \frac{x^{l-3/2}\sqrt{1-x}}{1-tx}\dd x .
\]
For even $l\ge2$, $b^l/(1-btx)$ increases with $b\in[0,1]$ for $|t|\le1$ and $0<x<1$. Bounding the integral by its value at $t=1$ gives
\begin{equation}\label{eq:remainder}
 0\le\phi_l(bt)\le\phi_l(t)\le\tau_l |t|^l,\qquad
 \tau_l=4^{1-l}\binom{2l-2}{l-1}.
\end{equation}
Put $\gamma=n/d$, $x=(1-1/\gamma)_+$ and define
\[
 B=\max\left\{\frac1{1+\sqrt{1-x}},\,\frac12+\frac{\gamma x^2}{2(1+\sqrt x)^2}\right\},
 \qquad C=\E\phi_2(T)=1-\frac{2^{d-3/2}\Gamma(d/2)^2}{\sqrt\pi\,\Gamma(d-1/2)} .
\]
For $C$ use $(1-T)/2\sim\operatorname{Beta}((d-1)/2,(d-1)/2)$ when $d>1$ and $T=\pm1$ when $d=1$. With $p_{d,n}$ as in Section~\ref{sec:guarantee}, the constants in \eqref{eq:finite} are
\[
 \begin{aligned}
 A&=\max\left\{0,\ B-nC,\ \max_{2\le j\le 2p_{d,n}}\tau_{2j}(1-n\beta_{2j})\right\},\\
 H_0&=\frac d{d+1} M_{2d},\qquad
 \frac1\kappa=\frac1{7-15/(d+3)}+\frac1{8d},\qquad
 M_d=\sqrt{\frac2d}\,\frac{\Gamma((d+1)/2)}{\Gamma(d/2)} .
 \end{aligned}
\]

\subsection{One integral for both bounds}

\begin{proof}[Proof of Theorem~\ref{thm:finite}]
Scale both distributions by $1/\sqrt d$ and let $\sigma$ be their signed difference, design minus Gaussian. Write a scaled point as $x=ru$ with $u$ any unit direction at zero. Denote the radial laws by $\mu=\sum_iw_i\delta_{r_i}$ and $\nu$, respectively. From $\int_0^\infty(1-e^{-az})z^{-3/2}\dd z=2\sqrt{\pi a}$ we get, with $\alpha=1/(2\sqrt{2\pi})$,
\begin{equation}\label{eq:squaresplit}
 \begin{aligned}
 M_dR/n&=\alpha\int_0^\infty I(z) z^{-3/2}\dd z,\\
 I(z)&=\iint e^{-z\norm{x-y}^2}\dd\sigma(x)\dd\sigma(y)
 =\sum_{j\ge0}\frac{(2z)^j}{j!}
 \left\|\int e^{-zr^2}x^{\otimes j}\dd\sigma(x)\right\|^2 .
 \end{aligned}
\end{equation}
Apply the integral identity to each probability product before subtracting. For the series, expand $e^{2z x^\top y}$ inside the kernel. The absolute series with the two radial factors is bounded by one. All the resulting squares are nonnegative.

The design diagonal contributes at least $\sum_iw_i^2\ge1/n$ to $I(z)$. Each mixed integral is at most $\Phi(z)=(1+2z/d)^{-d/2}$ by Gaussian integration. Hence $I(z)\ge1/(2n)$ for $z\ge d((4n)^{2/d}-1)/2$. Integrating over this interval proves the second bound in \eqref{eq:finite}.

For the first bound, separate the radial and directional terms in \eqref{eq:squaresplit}. The degree-zero term gives
\[
 D_{\rm rad}=\alpha\int_0^\infty\Delta(z)^2z^{-3/2}\dd z,\qquad
 \Delta(z)=\int e^{-zr^2}\dd(\mu-\nu)(r).
\]
For a pair of radii set $K=\sqrt{(r^2+s^2)/2}$, $b=2rs/(r^2+s^2)$ and $H=Kb^2$, with $b=0$ at $r=s=0$. Subscripts $\mu\nu$ denote integration against the two laws, and $ia$ denotes evaluation at $r_i,r_a$. At degree $j\ge1$ the gamma integral gives
\[
 \alpha\int_0^\infty \frac{(2zrs)^j}{j!} e^{-z(r^2+s^2)} z^{-3/2}\dd z=c_j Kb^j.
\]
Termwise integration is justified by $Kb^j\le K\le r+s$ and finite first moments. In particular $Kb^j$ is an integral of outer products of nonnegative functions. Split $u^{\otimes j}$ into its spherical mean $m_j$ and its deviation. The two are orthogonal since $\ip{u^{\otimes j}}{m_j}=\norm{m_j}^2=\beta_j$. The Gaussian deviation integrates to zero at each radius. Thus the degree contributes two nonnegative terms to $M_dR/n$, with $t_{ia}=u_i^\top u_a$,
\[
 c_j\beta_j(Kb^j)_{\mu-\nu,\mu-\nu}
 \quad\text{and}\quad
 c_j\sum_{i,a}w_iw_a (Kb^j)_{ia}(t_{ia}^j-\beta_j).
\]

\subsection{Eliminating the radii}

We first reduce the problem to a single inequality. Suppose the directional terms sum to at least $A H_{\mu\mu}/n$ for some $A\ge0$. For two independent Gaussian radii, $r^2/(r^2+s^2)$ has law $\operatorname{Beta}(d/2,d/2)$ independently of $K$, so $H_{\nu\nu}=H_0$. Put $h=H_{\mu\nu}/H_0$. Cauchy--Schwarz for $H$ gives $H_{\mu\mu}\ge H_0 h^2$ and $H_{\mu-\nu,\mu-\nu}\ge H_0(h-1)^2$.

The same deviation $h-1$ is controlled by $D_{\rm rad}$. Since $\Phi$ is the transform of $\nu$, the degree-two integral and integration by parts give
\[
 H_0=16\alpha\int_0^\infty\sqrt z\,(\Phi')^2\dd z,\qquad
 H_0(h-1)=-16\alpha\int_0^\infty\Delta(z)(\sqrt z\,\Phi')'\dd z .
\]
The boundary terms vanish since $\Delta$ is bounded and $\sqrt z\,\Phi'$ vanishes at both ends. Under the probability density proportional to $\sqrt z\,(\Phi')^2$, $U=2z/(d+2z)$ has law $\operatorname{Beta}(3/2,d+1/2)$. Using $2\sqrt z(\sqrt z\,\Phi')'/\Phi'=1-(d+2)U$, Cauchy--Schwarz yields
\[
 H_0(h-1)^2\le4D_{\rm rad}\E\big[(1-(d+2)U)^2\big]
 =\left(7-\frac{15}{d+3}\right)D_{\rm rad}.
\]
Add the degree-two radial term with $c_2\beta_2=1/(8d)$ and minimize the resulting quadratic at $h=n/(n+\kappa A)$. This gives
\begin{equation}\label{eq:remlower}
 M_d R\ge H_0\left[Ah^2+\frac n\kappa(h-1)^2\right]
 \ge\frac{H_0 A}{1+\kappa A/n}.
\end{equation}

\subsection{A common directional bound}

It remains to prove the assumed bound $A H_{\mu\mu}/n$. Keep the directional squares from an even degree $l\ge2$ onwards. Their sum is
\[
 \sum_{i,j} w_iw_jK_{ij}
 \big[\phi_l(b_{ij}t_{ij})-\E\phi_l(b_{ij}T)\big].
\]
In the first term keep just the diagonal by \eqref{eq:remainder}. It contributes $\tau_l\sum_iw_i^2r_i\ge\tau_l H_{\mu\mu}/n$, since $H=\sqrt{rs}\,b^{3/2}\le\sqrt{rs}$ and $(\sum_iw_i\sqrt{r_i})^2\le n\sum_iw_i^2 r_i$. In the second term, symmetry and positivity of the even coefficients give $\E\phi_l(bT)\le b^2\E\phi_l(T)\le b^2\tau_l\beta_l$. Thus \eqref{eq:remlower} holds with $A=\tau_l(1-n\beta_l)_+$ at any even order.

For $l=2$ we can improve the diagonal estimate by proving
\begin{equation}\label{eq:dirB}
 n\sum_{i,j}w_iw_j K_{ij}\phi_2(b_{ij}t_{ij})\ge B H_{\mu\mu}.
\end{equation}
Subtracting the spherical means will then give the remaining term $B-nC$ in $A$. Write $\phi_2(t)=t^2 f(t)$, where $f(t)=1/[2(1+\sqrt{1-t})^2]$ is increasing and convex on $(-\infty,1]$.

For the second entry of $B$, suppose $\gamma>1$ and take the tangent $a+ct$ to $f$ at $t_0=-1/(\gamma-1)$. Thus $a,c\ge0$ and $\phi_2(t)\ge at^2+ct^3$. Keep the diagonal excess $m=\phi_2(1)-a-c\ge0$. The centered squares at degrees two and three give
\[
 n\sum_{i,j}w_iw_j K_{ij}\phi_2(b_{ij}t_{ij})
 \ge a\gamma H_{\mu\mu}+mn\sum_iw_i^2 r_i
 \ge (a\gamma+m)H_{\mu\mu}.
\]
The slope cancels in $a\gamma+m=1/2+(\gamma-1)f(t_0)$, the second entry of $B$. For $\gamma\le1$ the diagonal alone gives $1/2$.

\subsection{The projection bound}

To obtain the first entry of $B$, we use the linear dependencies among the directions. Write $G_{ij}=t_{ij}$ and set
\[
 F_{ii}=\tfrac12,\qquad F_{ij}=\phi_2(-|G_{ij}|)\quad(i\ne j).
\]
Since $f$ is increasing, $K_{ij}\phi_2(b_{ij}t_{ij})\ge H_{ij}F_{ij}$. As $H$ is an integral of outer products of nonnegative vectors, it suffices to show
\[
 v^\top Fv\ge\frac{(\sum_i v_i)^2}{n+\min(n,\sqrt{nd})}
 \qquad(v_i\ge0).
\]

Put $U=\ker(G\operatorname{diag}(v))$. We choose a weighted inner product on $U$ so that the diagonal of its projection controls all the off-diagonal terms. For $z\in[0,1]^n$ let $S=\operatorname{diag}(\sqrt{1+z_i})$, let $P$ project orthogonally onto $SU$ and set $C=S^{-1}PS^{-1}$. Completing the square on $SU$ gives
\[
 C_{ii}=\max_{x\in U}\left\{2x_i-\sum_j(1+z_j)x_j^2\right\}.
\]
Hence $0\le C_{ii}\le1$ and $z\mapsto(1-C_{ii})_i$ is increasing. This map has a fixed point. Indeed, for any increasing self-map $f$ of the cube, $z=\sup\{x:x\le f(x)\}$ satisfies $z\le f(z)$, so $f(z)\le z$ by maximality.

At this point $C_{ii}=1-z_i$ and $P_{ii}=1-z_i^2$. Since the columns of $C$ lie in $U$ and $P^2=P$,
\[
 \sum_j C_{ij}v_jG_{ij}=0,\qquad
 \sum_{j\ne i}P_{ij}^2=(1-z_i^2)z_i^2,\qquad
 \sum_i z_i^2=n-\dim U\le\min(n,d).
\]
If $z_i=0$, then $P_{ii}=1$ and all other entries in its row vanish. The kernel identity forces $v_i=0$, so we can omit this index from the sums below.

For $i\ne j$, positive semidefiniteness of $C$ gives $|C_{ij}|\le\sqrt{(1-z_i)(1-z_j)}\le1-\sqrt{z_i z_j}$. Put $y=\sqrt{1+|G_{ij}|}-1$ and complete the square,
\[
 2F_{ij}+C_{ij}G_{ij}
 \ge (1-|C_{ij}|)y^2-2|C_{ij}|y
 \ge-\frac{C_{ij}^2}{\sqrt{z_i z_j}} .
\]
Multiply by $v_iv_j$ and sum. Set $b_i=v_i/[(1+z_i)\sqrt{z_i}]$ when $z_i>0$ and zero otherwise. The inequality $2b_ib_j\le b_i^2+b_j^2$ gives
\[
\begin{aligned}
 2v^\top Fv
 &\ge\sum_i(2-z_i)v_i^2-\sum_{i\ne j}P_{ij}^2 b_i b_j\\
 &\ge\sum_i\big[(2-z_i)v_i^2-(1-z_i^2)z_i^2 b_i^2\big]
 =2\sum_i\frac{v_i^2}{1+z_i}.
\end{aligned}
\]
By Cauchy--Schwarz, $(\sum_i v_i)^2\le(n+\sum_i z_i)v^\top Fv$ and $\sum_i z_i\le\min(n,\sqrt{nd})$. This proves the first entry of $B$, hence \eqref{eq:dirB}. Substitution into \eqref{eq:remlower} proves the first bound in \eqref{eq:finite}.
\end{proof}

\proofsection{Uniform approximation in linear time}{Theorem}{thm:many}\label{sec:manyproof}

\begin{proof}[Proof of Theorem~\ref{thm:many}]
On the line, the $n$ midpoint quantiles are optimal by \eqref{eq:cdf} and can be computed in $O(n)$ time. For $d\ge2$, we construct $Q$ in $O(nd)$ time and prove
\[
 \frac{n^{-1/d}}{\sqrt p}\lesssim R^*_{d,n}\le R^{\rm eq}_{d,n}\le\E R(Q)
 \lesssim\frac{n^{-1/d}}{\sqrt p}.
\]
Only the outer inequalities need proof. Here $p$ is the degree in Section~\ref{sec:guarantee}, and $\lesssim$ denotes a bound up to a universal constant.

\subsection{The lower bound and the cost of equal weights}

At order $l=4p$, Stirling's formula in \eqref{eq:remainder} gives $\tau_l\asymp p^{-1/2}$. The angular bound $A$ in Theorem~\ref{thm:finite} is at least $\tau_l(1-n\beta_l)_+$. Since $M_d,H_0\asymp1$ and $\kappa$ is bounded, this and the second bound in \eqref{eq:finite} give
\[
 \sqrt p\,L_{d,n}\gtrsim (1-n\beta_{4p})_+,\qquad
 \sqrt d\,L_{d,n}\gtrsim n^{-1/d}.
\]
The second estimate controls the loss in the first. When $p<d$, compare the factors of the moment product in Appendix~\ref{sec:finiteproof} with the binomial coefficient defining $p$,
\[
 \binom{d+p}{p}\beta_{2p}
 =\prod_{i=0}^{p-1}\frac{(d+i+1)(2i+1)}{(d+2i)(i+1)}\le2^p,\qquad
 \frac{\beta_{4p}}{\beta_{2p}}\le(4p/d)^p.
\]
Thus $n\beta_{4p}\le(8p/d)^p$ for $p<d$. If $8p<d$, this is at most $\sqrt{8p/d}$. Otherwise $\sqrt{8p/d}\ge1$. In either case $\min(1,n\beta_{4p})\le\sqrt{8p/d}$. Combining the estimates gives
\[
 n^{-1/d}\le (1-n\beta_{4p})_+ + n^{-1/d}\min(1,n\beta_{4p})
 \lesssim\sqrt p\,L_{d,n}\le\sqrt p\,R^*_{d,n}.
\]

For $d\ge2$, the last term of \eqref{eq:ratio-main} is at most a constant times the unrestricted minimum. Indeed, $p\le 1+\log_2 n$ since $\binom{d+j}j\ge2^j$ for $j\le d$. Thus
\[
 \frac{\sqrt{\log n}/n}{n^{-1/d}/\sqrt p}
 \le \sqrt{\frac{p\log n}{n}}\lesssim1 .
\]

On the line let $F$ be the standard Gaussian distribution function. We use \eqref{eq:cdf} to compare the two minima. With unrestricted weights write $F=\sin^2\theta$, $0\le\theta\le\pi/2$, and round $\theta$ to the nearest multiple $\alpha$ of $\pi/(2n)$, breaking ties upwards. Then $G=\sin^2\alpha$ has at most $n$ jumps. Since $|\theta-\alpha|\le\min(\theta,\pi/2-\theta)\le\sin(2\theta)$,
\[
 |F-G|=|\sin(\theta-\alpha)\sin(\theta+\alpha)|
 \le\frac{\pi}{2n}\sin(2\theta).
\]
Now $\int F(1-F)\dd t=\E|Z-Z'|/2$, so $R^*_{1,n}\lesssim1/n$.

For the exact equal-weight solution, put $b(u)=\operatorname{dist}(u,\mathbb Z)^2$, a periodic function of mean $1/12$. For $r=\sqrt{2\log n}$,
\[
 n^2\energy(Q,P)=2\int_{\R} b(nF(t))\dd t=\frac r3+O(1).
\]
Indeed, on $[-r,r]$ substitute $u=nF(t)$. The weight $1/(nF'(t))$ is monotone on each half and bounded by $\sqrt{2\pi}$. Since $b-1/12$ has a bounded primitive, integration by parts gives an $O(1)$ error. Outside this interval $b(nF(t))\le n^2 e^{-t^2}$ by the Gaussian tail bound, so the tails contribute $O(1)$ as well. This proves \eqref{eq:ratio-main} for $d=1$. It remains to construct an equal-weight design for $d\ge2$.

\subsection{Balancing digits inside boxes}\label{sec:boxes}

Set $K=2^8$ so that scoring uses at most one byte per coordinate. Start with $n$ places in the unit cube. In any box with $N>K^d$ places, split the interval $I=[a,b]$ maximizing
\[
 z(I)=\frac{b-a}{\min(b,1-a)} .
\]
Divide its length in the ratio $\lfloor N/2\rfloor:\lceil N/2\rceil$ and assign these numbers of places to the children. Each final box has volume $N/n$. We sample independently across boxes, rescale to the coordinate intervals and finally apply the normal quantile.

Write $z=\max_i z(I_i)$ for the box containing a uniform point $U$ of the cube. A split reduces the largest value by at most a factor three and cannot increase it. Thus $z$ stays within a factor three of the geometric mean, giving
\begin{equation}\label{eq:boxscale}
 \E z\le3K n^{-1/d}
 \left(\int_0^1\min(u,1-u)^{-1/d}\dd u\right)^d
 \lesssim n^{-1/d},
\end{equation}
since $\min(b,1-a)\ge\min(U_i,1-U_i)$ and the integral raised to the power $d$ is $2(1-1/d)^{-d}\le8$.

\paragraph{One sequence per box.}
Use the first $N$ rows of a binary design with $B=2^m$ rows, where $m=\lceil\log_2 N\rceil$. For $N=1$ draw one uniform point. Otherwise identify integers with their $m$ bits, write $\oplus$ for bitwise addition modulo two and take dot products modulo two. Each digit position in each coordinate has a label $v$. Its digit in row $g=0,\ldots,N-1$ is $g\cdot v$. After choosing the labels, flip each digit with probability $1/2$, independently across positions and coordinates but identically across rows. Append independent uniform remainders after digit $m$. Each row is then uniform in the box.

We impose two balance conditions, one for single coordinates and one for several coordinates together. Set
\[
 q=2^{\lceil m/2\rceil},\qquad
 h=\max\left\{0\le j\le d:4^j\binom{d+j}{j}\le q\right\}.
\]
A \emph{mask} selects digit positions. Its length on an axis is the last selected position there, or zero if none is selected. Write $|A|$ for the sum of these lengths and $v_A$ for the bitwise sum of the labels in mask $A$.

Visit digits $j=1,\ldots,m$ on one axis at a time. At each step, draw up to $K$ candidates uniformly from the admissible labels. Select one using only these draws and past choices. Two conditions define admissibility.
\begin{enumerate}
\item The first $j$ labels on this axis must be linearly independent in their low $j$ bits. Thus every aligned group of $2^j$ rows visits all $2^j$ equal subintervals once.
\item For every nonempty mask $A$ ending here with $|A|\le h$, require $v_A\not\equiv0\bmod q$. Thus every joint prefix of total length at most $h$ is balanced in every aligned group of $q$ rows.
\end{enumerate}
Here an aligned group starts at a multiple of its size. The counts follow by varying the low bits of the row index. The first condition excludes exactly half the labels by induction. For $h\le1$ it already implies the second condition. Otherwise there are at most $\binom{d+h}h$ length vectors and at most $2^{h-1}$ masks per nonzero vector, since each last selected digit is fixed. Each mask excludes one residue modulo $q$. Hence at least $B/4$ choices remain. Conditioning on all selections before the last digit of any fixed nonempty $A$ gives
\begin{equation}\label{eq:masks}
 \Pr(v_A=v)\le 4K/B\quad\text{for every }v.
\end{equation}
Indeed at least one of the candidates must take the required value. Thus the guarantee only requires a bounded number of candidates. We describe the score below.

To relate the number of balanced digits to the lower bound, we show $p\le8(h+1)$. Write $C_j=\binom{d+j}j$. After any split, $N\ge K^d/2$ implies $q\ge16^d\ge4^d C_d$, so $h=d$. Otherwise $N=n$. Set $j=h+1$. It suffices to consider $8j\le d$. Then
\[
 C_{2j}\binom{2j}j=C_j\binom{d+2j}j\ge C_j^2,
 \qquad \frac{C_i}{C_{i-1}}=\frac{d+i}i\ge2\quad(i\le d).
\]
By maximality of $h$, $C_{8j}\ge 2^{6j}C_{2j}\ge(4^j C_j)^2>q^2\ge n$.

\subsection{Error of a block}

For an interval $I=[a,b]$, let $X$ be the standard normal quantile of $a+(b-a)U$ with $U$ uniform on $[0,1]$. Then
\[
 \operatorname{Var}X\le 2\pi z(I)^2.
\]
Indeed the variance of a truncated standard normal is at most one by integration by parts. For truncation to $[A,B']$ with conditional mean $\mu$ the boundary correction has sign $(A-\mu)\varphi(A)-(B'-\mu)\varphi(B')\le0$, where $\varphi$ is the normal density. This suffices when $z(I)\ge1/2$. Otherwise the quantile derivative on $I$ is at most $\sqrt{2\pi}/\min(b,1-a)$ by concavity of the normal density evaluated at its quantile, using its values at $0,1/2,1$.

Conditioning on the first $j$ bits of $U$ divides $I$ into $2^j$ equal intervals. For the $k$th interval $J$ from the left,
\[
 z(J)\le \frac{z(I)}{\min(k,2^j+1-k)}
\]
by substitution. Squaring and averaging shows that the expected conditional variance is $O(2^{-j}z(I)^2)$.

We bound the variance of the empirical characteristic function. Balance cancels short masks on complete groups. The variance estimate above controls the total contribution of long masks. For a real frequency $\omega_i$, let $f_i(U)=e^{\mathrm i\omega_i X}$ with $I=I_i$. Expand its conditional mean given the first $m$ bits in the orthonormal Walsh basis $(-1)^{a\cdot u}$ on uniform binary words $u$. Assign each mask $a$ probability equal to the squared modulus of its coefficient and assign the unused probability to a symbol of length $m+1$. This is possible since $|f_i|=1$. Writing $\operatorname{Var}(Y)=\E|Y-\E Y|^2$, projection onto the first $j$ bits and Parseval give for the length $L_i$
\[
 \Pr(L_i>j)=\E\operatorname{Var}(f_i\mid\text{first }j\text{ bits})
 \lesssim \omega_i^2 z(I_i)^2\,2^{-j},\qquad 0\le j\le m ,
\]
by the preceding variance estimate and the Lipschitz bound for the exponential. Independent choices across coordinates give the squared coefficients of the product. Summing over $j$ yields $\E L\lesssim z^2\norm\omega^2$ for $L=\sum_iL_i$.

Let $\widehat f$ average the product over the first $N$ rows. The random flips make distinct masks orthogonal in expectation. For any row set $S$, orthogonality of the binary characters gives
\[
 \sum_{v<B}\left|\sum_{g\in S}(-1)^{g\cdot v}\right|^2=B|S|.
\]
For a nonempty mask $A$ with $|A|\le h$, every complete group of $q$ rows cancels. Apply \eqref{eq:masks} to the remaining rows, or to all rows for a longer mask. The factor multiplying its squared coefficient satisfies
\[
 \E\left|\frac1N\sum_{g<N}(-1)^{g\cdot v_A}\right|^2
 \le\frac{4K}{N^2}
 \begin{cases}
 N\bmod q & |A|\le h,\\
 N & |A|>h .
 \end{cases}
\]
The independent remainders contribute $1/N$ times the probability of at least one unused symbol, by conditional variance and Parseval. This event implies $L>h$ since $h\le\log_2 q\le m$. Since $q/N\le4/q\lesssim1/(h+1)$, Markov's inequality now gives
\begin{equation}\label{eq:digitalvariance}
 \operatorname{Var}(\widehat f)
 \lesssim\frac1N\left(\frac{q}{N}\Pr(L>0)+\Pr(L>h)\right)
 \lesssim\frac1N\min\left(1,\frac{z^2\norm\omega^2}{h+1}\right).
\end{equation}

Let $P_{\rm box}$ be the conditional Gaussian law of this box and $Q_N$ its empirical measure. Each row has law $P_{\rm box}$, so $\E\widehat f=\int e^{\mathrm i\omega^\top x}\dd P_{\rm box}(x)$. For $\omega\sim N(0,2s I_d)$ we have $\E_\omega e^{\mathrm i\omega^\top(x-y)}=e^{-s\norm{x-y}^2}$. Thus the kernel integral in \eqref{eq:squaresplit}, in the original units, gives
\[
 \E\energy(Q_N,P_{\rm box})
 =\frac1{2\sqrt\pi}\int_0^\infty \E_\omega\operatorname{Var}(\widehat f)\,\frac{\dd s}{s^{3/2}}
 \lesssim\frac{z\sqrt d}{N\sqrt p}.
\]
Here we used \eqref{eq:digitalvariance}, $p\le8(h+1)$, $\E\norm\omega^2=2sd$ and $\int_0^\infty\min(1,as)s^{-3/2}\dd s=4\sqrt a$. The same bound for $N=1$ follows from the coordinate variance bound since then $n=p=1$. Each box is unbiased for its conditional law, so independence cancels all cross terms. Weighting the last display by $(N/n)^2$ and summing gives $\E\energy(Q,P)\lesssim\sqrt{d/p}\,\E z/n$. By \eqref{eq:boxscale} and $\E\norm{Z-Z'}\asymp\sqrt d$, we obtain $\E R(Q)\lesssim n^{-1/d}/\sqrt p$. This proves the error bounds in Theorem~\ref{thm:many} and \eqref{eq:ratio-main}. It remains to show how to choose the digits in $O(nd)$ time.

\subsection{Choosing the digits in linear time}\label{sec:score}

Any choice obeying the two balance conditions and the sampling rule gives the error bound. We favor separation by minimizing Gaussian similarity at $s=N^{1/d}/d$, the geometric mean of the scales $1/d$ for the whole distribution and $N^{2/d}/d$ for a typical cell.

Digit differences depend on the row pair only through $u=g\oplus g'$. Let $x_r$ be the $r$th midpoint normal quantile, indexed from zero among $J=\min(B,K)$ levels. If two rows on one axis have bitwise difference $a$ in their first $\log_2 J$ bits, their mean similarity over the flips is
\[
 F(a)=\frac1J\sum_{r=0}^{J-1}\exp[-s(x_r-x_{r\oplus a})^2].
\]
Compute $F$ once per box before rescaling. For each $u$, multiply its ordered pair count by $F(a)$ for each completed axis. For the current axis average $F$ over completions of the prefix. At each leading digit take the first of $J$ independent admissible candidates minimizing the sum of these products over $u$. Use one draw per later digit.

\paragraph{Computational cost.}
Use $O(\log(nd+2))$-bit words. Difference zero occurs $N$ times. For $t$ a power of two and $t\le u<2t$, adding $u$ bitwise swaps the halves of each aligned block of $2t$ rows. Only the last $r=N\bmod 2t$ rows can lose partners, giving $N-\min(r,2t-r)$ pairs per difference. Computing all these counts takes $O(B)$ time.

Since $J\le K$, scoring costs $O(B)$ per axis. Each child mean is the parent mean plus or minus half the difference of the two child means. The sign $(-1)^{u\cdot v}$ allows a Walsh transform for $m\le J$. Otherwise, tabulate the parity of all $B$ words in $O(B)$ time, using the parity of the first $m-1$ bits and the last bit. Each sign then takes one bitwise intersection and one lookup.

For $j\le h$, scan residues modulo $q$ and fill higher bits independently. Group masks on completed axes by length and extend them with subsets of the current axis's earlier digits. Each short mask is visited once at its last digit, and scans cost $O(dhq)=O(dB)$. For $j>h$, flip bit $j$ of a uniform combination of this axis's earlier labels to leave their span modulo $2^j$, then randomize higher bits. Double the list of combinations at each step. Transposing the labels and doubling the row list once per input bit costs $O(m^2+B)=O(B)$ per axis. Each box therefore costs $O(Nd)$ since $B<2N$. The box counts sum to $n$, and fewer than $n$ splits cost $O(d)$ each. The total running time is $O(nd)$.
\end{proof}

\subsection{When the error tends to zero}

\begin{proof}[Proof of Corollary~\ref{cor:threshold}]
By \eqref{eq:ratio-main}, $R^*_{d,n}\to0$ exactly when $n^{-1/d}/\sqrt p\to0$. This forces $n\to\infty$ since $p\le n$, so the extra term $\sqrt{\log n}/n$ also vanishes. Theorem~\ref{thm:many} gives the first equivalence.

For the second, put $\rho=n^{-1/d}/\sqrt p$. Two explicit inequalities relate $\rho$ to the logarithmic ratio. First,
\[
 \rho^2\log n\le\log(d+1).
\]
If $n\le\binom{d+p}p$, this follows from $\binom{d+p}p\le(d+1)^p$. Otherwise $p=d$. With $y=(\log n)/d$ the claim becomes $y\le e^{2y}\log(d+1)$, which holds since $y\le(1+2y)/2\le e^{2y}\log2$. Hence $\rho\to0$ if the logarithmic ratio diverges.

Conversely, suppose $n\le(d+1)^a$ for an integer $a\ge0$. Then $n^{-1/d}\ge e^{-a}$ since $\log(d+1)\le d$. Moreover $p\le(a+1)!$. Otherwise $a+1<p$, and the definition of $p$ gives
\[
 \frac{(d+1)^{a+1}}{(a+1)!}\le\binom{d+a+1}{a+1}<n\le(d+1)^a,
\]
so $d+1<(a+1)!<p\le d$, a contradiction. Thus $\rho\ge e^{-a}/\sqrt{(a+1)!}$, and $\rho$ cannot tend to zero along a sequence on which the logarithmic ratio has a bounded subsequence.
\end{proof}

\paragraph{The rate in fixed dimension.}
For fixed $d\ge2$, the rate $n^{-1-1/d}$ of the equal-weight minimum of $\energy(Q,P)$ can also be obtained without the construction. The lower bound follows from \eqref{eq:finite}. For the upper bound, \citet[Theorem~1.7]{quattrocchi2024AsymptoticsOptimalEmpirical} allows one to transport the Gaussian to $n$ equally weighted atoms at mean distance $O_d(n^{-1/d})$. Draw one point independently from the mass sent to each atom. In expectation, terms involving different atoms cancel. By the triangle inequality, the remaining energy distance is at most twice the mean transport distance divided by $n$.

\proofsection{Designs with a common radius}{Theorem}{thm:ratio}\label{sec:commonproof}

This appendix describes designs for the standard Gaussian whose points all have the same distance from the origin, except possibly for one point at the origin. We first choose the directions, then the radius, and finally prove that the designs are asymptotically optimal when $n/d\to\infty$ and $n/d^2\to0$.

\subsection{Reducing the problem to directions}

Let $P=N(0,I_d)$ and $n,d\ge2$. Put equal weights at $x_i=ru_i$ with $\norm{u_i}=1$. Beyond $2d$ points we also allow one $u_i=0$. Write $c$ for the number of points at the origin and $N=n-c$. By rotational symmetry, every nonzero point has the same mean distance $g(r)=\E\norm{re_1-Z}$ to a Gaussian draw. Thus \eqref{eq:cost} becomes
\begin{equation}\label{eq:fit}
 J(Q)=\frac2n\{N[g(r)-ar]+c\,g(0)\},\qquad
 a=\frac1{nN}\sum_{1\le i<j\le n}\norm{u_i-u_j}.
\end{equation}
For fixed $c$, the directions enter only through $a$. A larger sum of pairwise distances improves the design at \emph{every} positive radius. We can therefore choose the directions first and then solve the single equation $g'(r)=a$.

If the directions sum to zero, then $a$ can also be written as
\begin{equation}\label{eq:screen}
 a=\frac{(N-D/N)/\sqrt2+c}{n},\qquad
 D=\sum_{i,j\le N}\phi_2(u_i^\top u_j),\qquad
 \phi_2(t)=1-\sqrt{1-t}-t/2 .
\end{equation}

\subsection{Choosing directions}\label{sec:directions}

\paragraph{One simplex, $n\le d+1$.}
As shown in Section~\ref{sec:few}, a centered regular simplex maximizes $a$ when $c=0$.

To construct a simplex with $j$ vertices, normalize the vectors $e_i-\one/j$ in $\R^j$ and identify their span with $\R^{j-1}$. Any two distinct vertices have inner product $-1/(j-1)$. An explicit orthonormal basis for this span has columns
\[
 \frac{e_1+\cdots+e_k-k e_{k+1}}{\sqrt{k(k+1)}},\qquad 1\le k<j .
\]
The rows of the basis matrix, scaled to unit length, give the required coordinates.

\paragraph{Orthogonal simplices, $d+1<n\le2d$.}
Divide $n$ vertices into $n-d$ groups whose sizes differ by at most one. Use a centered regular simplex in each group and disjoint sets of coordinates for different groups. A group of size $j$ uses $j-1$ coordinates. Summing over the groups gives exactly $d$. At $n=2d$ every group has size two and the directions are $\pm e_1,\ldots,\pm e_d$. Figure~\ref{fig:directions} illustrates the rule for $d=3$.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1.32cm,y=1.32cm,
  rim/.style={draw=black!25,thin}, edge/.style={draw=ink,line width=.8pt},
  vertex/.style={circle,fill=ink,inner sep=2.15pt},font=\small]
\foreach \x/\j in {0/4,3.35/5,6.70/6}{
  \begin{scope}[shift={(\x,0)}]
  \draw[rim] (0,0) circle[radius=1];
  \node at (0,-1.25) {$n=\j$};
  \coordinate (N) at (0,.9165);
  \coordinate (S) at (0,-.9165);
  \ifnum\j=4
    \foreach \a in {10,130,250}{
      \coordinate (v\a) at ({.94281*cos(\a)},{.37712*sin(\a)-.3055});
    }
    \fill[ink!7] (v10)--(v130)--(v250)--cycle;
    \draw[edge,dashed] (v10)--(v130);
    \draw[edge] (v10)--(v250)--(v130);
    \foreach \a in {10,130,250}{\draw[edge] (N)--(v\a) node[vertex]{};}
    \node[vertex] at (N) {};
  \else
    \draw[rim] (0,0) ellipse [x radius=1,y radius=.4];
    \ifnum\j=5
      \foreach \a in {10,130,250}{
        \coordinate (v\a) at ({cos(\a)},{.4*sin(\a)});
      }
      \draw[edge,fill=ink!7] (v10)--(v130)--(v250)--cycle;
      \foreach \a in {10,130,250}{\node[vertex] at (v\a) {};}
    \else
      \foreach \a in {30,120}{
        \draw[edge] ({cos(\a)},{.4*sin(\a)}) node[vertex]{} --
                   ({-cos(\a)},{-.4*sin(\a)}) node[vertex]{};
      }
    \fi
    \draw[edge] (N) node[vertex]{} -- (S) node[vertex]{};
  \fi
  \end{scope}
}
\end{tikzpicture}
\caption{Unit directions in three dimensions. A tetrahedron uses all three coordinates. With five points, a triangle uses two coordinates and an opposite pair uses the third. With six points, each coordinate carries one pair.}\label{fig:directions}
\end{figure}

\paragraph{Repeated groups, $n>2d$.}
Put one point at the origin if $n$ is odd, so that $N=n-c$ is even. An opposite pair already uses one coordinate for two points. To fit more points, we put more directions into each group and let several groups share coordinates. We use the following groups of $b$ unit vectors in $\R^p$.
\begin{itemize}
\item The opposite pair $\pm1$, with $b=2$ and $p=1$.
\item For each odd prime $r$, a group with $b=(r+1)(r^3+1)$ and $p=r(r^2-r+1)$. Its vectors sum to zero, and the inner products of any one of them with all $b$ vectors are
\begin{equation}\label{eq:twovalues}
 1\ \text{once},\qquad -1/r\ \text{repeated }r(r^2+1)\text{ times},\qquad
 1/r^2\ \text{repeated }r^4\text{ times}.
\end{equation}
Appendix~\ref{sec:blocks} gives the coordinates.
\end{itemize}
For each group with $b\le N$ and $p\le d$, write $N=mb+s$ with $0\le s<b$. We use $m$ copies of the group and fill the $s$ remaining places with opposite pairs on $s/2$ separate coordinates. Put $q=\min\{m,\lfloor(d-s/2)/p\rfloor\}$ and skip the group if $q<2$. To arrange the copies in $pq$ coordinates, take unit vectors $v_0,\ldots,v_{m-1}$ in $\R^q$ and replace each direction $u$ of the group by
\[
 v_j\otimes u=(v_{j1}u,\ldots,v_{jq}u),\qquad 0\le j<m .
\]
Inner products then factor as $(v_j\otimes u)^\top(v_k\otimes u')=(v_j^\top v_k)(u^\top u')$. For $m=q$ the $v_j$ are the coordinate vectors, and for $m=q+1$ they form a regular simplex. For $m>q+1$ put $\delta=q\bmod2$. Among the integers $1\le k<m$ of parity $1-\delta$, take the smallest and sample another $\lfloor q/2\rfloor-1$ uniformly without replacement. With the chosen set $K$, let
\begin{equation}\label{eq:fourier}
 v_j=\sqrt{2/q}\,(\cos(\pi kj/m),\sin(\pi kj/m))_{k\in K},
 \qquad 0\le j<m ,
\end{equation}
and append the coordinate $1/\sqrt q$ if $\delta=1$. Sums and differences of the frequencies are even, so orthogonality over $j$ gives $\sum_jv_jv_j^\top=(m/q)I_q$. This also holds for the coordinate vectors and the simplex.

Among all groups we keep the directions with the largest $a$. Pairs are always available. The supplementary code searches more widely. It tries further groups and other ways to fill the remaining places, and it may also put a point at the origin when $n$ is even.

\subsection{Choosing the radius}\label{sec:fit}

An exact fit solves $g'(r)=a$. The root is unique because the strict triangle inequality off the line through $e_1$ makes $g$ strictly convex. Replacing the mean distance $g(r)$ by the root mean square $\sqrt{d+r^2}$ gives the explicit alternative
\begin{equation}\label{eq:trial}
 r_0=a\sqrt{d/(1-a^2)} .
\end{equation}
Write $Q$ for the design with the fitted radius and $Q_0$ for the one with radius $r_0$. The explicit radius costs very little, since for every $d\ge2$
\begin{equation}\label{eq:radius-loss}
 0\le R(Q_0)-R(Q)\le\frac{n}{8\sqrt2\,(d-1)^2}.
\end{equation}

\begin{proof}[Proof of \eqref{eq:radius-loss}]
The sum of squared distances between directions is $nN-\norm{\sum_i u_i}^2$. The directions are not all equal, so $a>0$, and Cauchy--Schwarz gives $a\le\sqrt{(n-1)/(2N)}\le1/\sqrt2$. For $r>0$ put
\[
 s=g'(r),\qquad h_r=r\sqrt{s^{-2}-1},\qquad L=r/s.
\]
Then $g_{h_r}(r)=L$ and $g_{h_r}'(r)=s$. The Gaussian proof of Lemma~\ref{lem:radius} needs only matching slopes, so \eqref{eq:contact} holds at $r$ with height $h_r$. For $t\ge r$ it gives $g'(t)\ge t/\sqrt{t^2+h_r^2}$, hence $h_t\le h_r$. We claim
\[
 d-1\le h_r^2\le\lim_{t\downarrow0}h_t^2=d^2/g(0)^2\le d+1 .
\]
Indeed the Gaussian kernel in \eqref{eq:projection} satisfies $(1-u^2)_+^{(d-1)/2}\le e^{-(d-1)u^2/2}$, giving the lower bound by \eqref{eq:slope}. Differentiating the translated Gaussian density at zero gives $g''(0)=\E[(Z_1^2-1)\norm Z]=g(0)/d$, since $\E\norm Z^3=(d+1)g(0)$. Cauchy--Schwarz gives $d^2\le g(0)\E\norm Z^3$.

At $r=r_0$ set $h=h_{r_0}$ and $x=\sqrt{1-a^2}$. Since $\min_t[g_h(t)-at]=xh$, \eqref{eq:contact} bounds the possible reduction in $g(r)-ar$ by
\[
 L-ar_0-xh
 =\frac{a^2(\sqrt d-h)^2}{L+ar_0+xh}
 \le \frac{a^2}{8(d-1)^{3/2}} .
\]
Here $|\sqrt d-h|\le1/(2\sqrt{d-1})$ and the denominator is at least $2\sqrt{d-1}$. In units of $R$ the saving is at most $\sqrt2N/g(0)$ times this bound, where $g(0)\ge d/\sqrt{d+1}\ge\sqrt{d-1}$. Since $a^2\le(n-1)/(2N)$, this proves \eqref{eq:radius-loss}.
\end{proof}

\subsection{Accuracy}\label{sec:commonratio}

Let $Q$ be the resulting design and write
\[
 \Gamma_{d,n}=\frac{\E R(Q)}{R^*_{d,n}} .
\]
Thus $\Gamma_{d,n}=1$ means that the construction attains the optimum.

\begin{thm}[Common radius]\label{thm:ratio}
Use either radius in Appendix~\ref{sec:fit} and sample frequencies as in Appendix~\ref{sec:directions}. As $d\to\infty$ with $d<n=o(d^2)$,
\[
 \Gamma_{d,n}=1+O\!\left(\frac dn+\left(\frac n{d^2}\right)^{1/5}\right).
\]
\end{thm}

Thus the relative error vanishes when $n$ grows faster than $d$ but slower than $d^2$. In this range both $\E R(Q)$ and $R^*_{d,n}$ tend to $5/16$. We compare each of them with this constant.

\begin{proof}
Write $\gamma=n/d$ and $\epsilon=n/d^2$. Since $n>d$, both $1/n$ and $1/d$ are at most $\epsilon$. By \eqref{eq:radius-loss} it suffices to consider the fitted radius, and for an upper bound we may replace it by $\sqrt d$.

\emph{Lower bound.} Stirling's formula gives $M_d=1-1/(4d)+O(d^{-2})$. Using \eqref{eq:remainder} at order four, the constant in Appendix~\ref{sec:finiteproof} satisfies $C=1/(8d)+O(d^{-2})$. The second entry of $B$ equals $1/2+(\gamma-1)f(-1/(\gamma-1))$, and the tangent of the convex function $f$ at zero gives $f(t)\ge1/8+t/16$. Hence $B\ge5/16+\gamma/8$ and
\[
 A\ge B-nC\ge5/16-O(\epsilon).
\]
Since $H_0=1+O(1/d)$ and $\kappa=O(1)$, Theorem~\ref{thm:finite} gives $R^*_{d,n}\ge L_{d,n}\ge5/16-O(\epsilon)$.

\emph{From directions to the error.} For the $N$ unit directions put $A_N=D/N=N^{-1}\sum_{i,j\le N}\phi_2(u_i^\top u_j)$. At radius $\sqrt d$, equations \eqref{eq:fit} and \eqref{eq:screen} give
\begin{equation}\label{eq:angular}
\begin{aligned}
 M_d R(Q)&=\frac Nn A_N
 +N\left(\frac{2g(\sqrt d)}{\sqrt{2d}}-1-M_d\right)
 +c(\sqrt2-1)(M_d-N/n)\\
 &\le\frac Nn A_N-\frac\gamma8+O(\epsilon).
\end{aligned}
\end{equation}
Indeed $g(\sqrt d)/\sqrt{2d}=\E\sqrt X$ for $X=(2d)^{-1}\sum_j(Z_j-1)^2$ by rotation. The mean of $X$ is one, its variance is $3/(2d)$ and its third central moment is $4/d^2$. For $y=x-1$ and $s=\sqrt x$,
\[
 1+\frac y2-\frac{y^2}8+\frac{y^3}{16}-\sqrt x=\frac{(s-1)^4(s^2+4s+5)}{16}\ge0
 \qquad(x\ge0).
\]
Taking the mean at $x=X$ gives $\E\sqrt X\le1-3/(16d)+1/(4d^2)$.

\emph{Upper bound for one group.} Let $n>2d$ and consider a group with $b/p\le\gamma$ and $b\epsilon=O(\epsilon^{1/5})$. Write $z_1,\ldots,z_b$ for the inner products of one vector of the group with all of them, and $B$ for the $b\times p$ matrix of the group. We use three sums. The cubes add to zero, the squares add to $b/p$, and $B^\top B=(b/p)I_p$. All three are immediate for pairs. For the other groups the first two follow from \eqref{eq:twovalues}, and the third is shown in Appendix~\ref{sec:blocks}. We claim
\begin{equation}\label{eq:onegroup}
 \E A_N\le\frac\gamma8+T_b+O(b\epsilon),\qquad T_b=\sum_{i=1}^b\phi_4(z_i).
\end{equation}

Expand $\phi_2(t)=t^2/8+t^3/16+\phi_4(t)$. Between two copies, each row of inner products is a multiple of $(z_i)$ up to order, so all cubes cancel. For the squares, the $mb$ directions in the copies satisfy $\sum_iu_iu_i^\top=(mb/(pq))I_{pq}$, and the sum of their squared inner products is the trace of the square of this matrix, $(mb)^2/(pq)$. The remaining pairs are orthogonal to the copies and contribute $O(b)$ in total. Therefore
\[
 A_N\le T_b+\frac N{8pq}+\frac1N\sum_{\rm cross}\phi_4(u_i^\top u_j)+O(b/N),
\]
where the last sum is over ordered pairs of directions in different copies. Since $b/p\le\gamma$, we have $mp\ge(N-b)/\gamma\ge d-O(b)$, and hence $pq\ge d-O(b)$. As $b\epsilon\to0$ implies $b=o(d)$, the second term is $\gamma/8+O(b\epsilon)$.

It remains to bound the cross terms. We claim $\E(v_j^\top v_k)^4=O(q^{-2})$ for $j\ne k$. This is immediate for coordinate vectors and the simplex. In \eqref{eq:fourier} put $\theta=\pi|j-k|/m$. Then
\[
 q\,v_j^\top v_k=\delta+2\cos(k_0\theta)+2Y,
\]
where $k_0$ is the smallest frequency and $Y$ is the sum of $\cos(k\theta)$ over the $\lfloor q/2\rfloor-1$ sampled frequencies. Over all $1\le k<m$ of parity $1-\delta$ the products $2\sin\theta\cos(k\theta)$ telescope to a difference of two sines, each at most $\sin\theta$ in absolute value. These cosines therefore add to at most one in absolute value. Without $k_0$, the sum $\sigma$ over the population from which we sample satisfies $|\sigma|\le2$.

Draw the sample one element at a time, and let $Y_h$ be the sum of the first $h$ values. Given these, the next value $x$ has mean $(\sigma-Y_h)/M$, where $M\ge1$ is the number of values left. Since $4Y^3(\sigma-Y)\le\sigma^2Y^2\le4Y^2$ and $|x|\le1$, expanding the powers of $Y_h+x$ gives
\[
 \E Y_{h+1}^2\le\E Y_h^2+3,\qquad
 \E Y_{h+1}^4\le\E Y_h^4+12\E Y_h^2+3 .
\]
By induction $\E Y_h^2\le3h$ and $\E Y_h^4\le18h^2$, which proves the claim.

By \eqref{eq:remainder}, $\phi_4(t)\le\tau_4t^4$. Each ordered pair of copies contributes at most $\tau_4\,b\,(v_j^\top v_k)^4\sum_iz_i^4$, and $\sum_iz_i^4$ is bounded. If $m=q$ the cross terms vanish. Otherwise $q\asymp d/p$, and the expected cross terms are at most of order
\[
 \frac{m^2b}{Nq^2}\lesssim\frac{n}{b}\cdot\frac{p^2}{d^2}\le b\epsilon .
\]
This proves \eqref{eq:onegroup}.

\emph{Choosing the group.} By \eqref{eq:fit} the error at a given radius decreases with $a$, so $\E R(Q)$ is at most the expected error for any one group. Together with \eqref{eq:angular} and \eqref{eq:onegroup} this gives
\[
 \E R(Q)\le T_b+O(b\epsilon).
\]
Put $T=\min\{\gamma,\epsilon^{-1/5}\}$. If $T\ge12$, Bertrand's postulate provides a prime $r$ with $T/4<r\le T/2$. Its group has $b/p=r+2+1/r\le\gamma$ and $b\epsilon=O(r^4\epsilon)=O(\epsilon^{1/5})$, and for large $d$ it also satisfies $b\le N$, $p\le d$ and $q\ge2$. Moreover, \eqref{eq:twovalues} and $\tau_4=5/16$ give
\[
 T_b\le\frac5{16}\sum_iz_i^4=\frac5{16}\left(1+\frac1r+\frac1{r^3}+\frac1{r^4}\right)=\frac5{16}+O(1/T).
\]
Since $1/T\le1/\gamma+\epsilon^{1/5}$, we obtain $\E R(Q)\le5/16+O(1/\gamma+\epsilon^{1/5})$. Dividing by the lower bound proves the theorem in this case.

If $T<12$, then $\gamma<12$ for large $d$, and we only need $\E R(Q)=O(1)$. For $n>2d$ this follows from the same estimate with pairs. For $n\le2d$ the directions form orthogonal simplices, and a point in a simplex with $j$ vertices contributes $\phi_2(1)+(j-1)\phi_2(-1/(j-1))\le1$ to $A_N$ by \eqref{eq:remainder}.
\end{proof}

\paragraph{Equal orthogonal simplices.}
For $d<n\le2d$ these designs are even optimal up to $O(1/d)$ if all simplices have the same number $j$ of vertices, for example for the $n=2d$ points $\pm re_i$. Then $1-1/\gamma=1/j$, and the contribution of each point to $A_N$ is
\[
 \phi_2(1)+(j-1)\phi_2\left(-\frac1{j-1}\right)=\frac1{1+\sqrt{1-1/j}} .
\]
This is the first entry of $B$. Hence the upper bound from \eqref{eq:angular} and the lower bound of Theorem~\ref{thm:finite} both equal $B-\gamma/8$ up to $O(1/d)$.

\paragraph{Why $n$ must stay below $d^2$.}
Suppose $n/d^2\to\infty$. By \eqref{eq:squaresplit}, $M_dR\ge nD_{\rm rad}$. Let $s$ be the common positive radius divided by $\sqrt d$, allowing one point at zero. For fixed $d$, pass to a subsequence with $s\to s_0\in[0,\infty]$. Fatou's lemma gives $\liminf D_{\rm rad}>0$ since $e^{-zs_0^2}$ cannot agree with $(1+2z/d)^{-d/2}$ for every $z>0$.

Now let $d\to\infty$. Along a subsequence take $d(s^2-1)\to a$ in the extended real line. For fixed $z>0$,
\[
 d\Delta(z)=d\big[e^{-zs^2}-(1+2z/d)^{-d/2}\big]+O(d/n)
 \longrightarrow -e^{-z}z(a+z).
\]
The error allows one point at zero. If $a$ is infinite the magnitude diverges. Otherwise Fatou's lemma applied to the integral for $D_{\rm rad}$ gives
\[
 \liminf d^2D_{\rm rad}\ge\frac1{2\sqrt{2\pi}}\int_0^\infty e^{-2z}z^{1/2}(a+z)^2\dd z
 =\frac{(a+3/4)^2}{16}+\frac3{128}.
\]
Thus $\liminf d^2R/n\ge3/128$ on every such subsequence, whereas $R^*_{d,n}\le1$ by independent sampling.

\subsection{Coordinates of the groups}\label{sec:blocks}

Fix an odd prime $r$. Use one unit vector $e$ and $r^2+1$ mutually orthogonal copies of $\R^{r-1}$ perpendicular to $e$, which gives $p=1+(r^2+1)(r-1)$ coordinates. In each copy place the same unit regular simplex with vertices $s_0,\ldots,s_{r-1}$. We index the copies by linear forms on four variables. Arithmetic in the indices is modulo the odd prime $r$. Choose any nonsquare $a$ and take the forms
\[
 \ell_{uv}(x)=x_1+ux_2+vx_3+(u^2-av^2)x_4
 \quad(0\le u,v<r),\qquad \ell_\infty(x)=x_4 .
\]
Write $s_i^{(\ell)}$ for vertex $i$ in copy $\ell$. With $w=\sqrt{1-r^{-2}}$ use the following unit vectors,
\[
 e,\qquad -e/r+w s_i^{(\ell)}\quad(\ell,i),\qquad
 e/r^2-(w/r)\sum_\ell s_{\ell(x)}^{(\ell)}
 \quad(x\in\{0,\ldots,r-1\}^4).
\]
Their sum is zero since each form takes each value equally often and the coefficients along $e$ cancel.

The simplex inner products give the two off-diagonal values in \eqref{eq:twovalues} immediately except between two vectors indexed by distinct $x,y$. If $k$ forms agree on $x,y$, their inner product is
\[
 [1+(r+1)(rk-r^2-1)]/r^4 .
\]
In fact $k=1$ or $r+1$. For $z=x-y$ with $z_4=0$, the last form vanishes and the affine equation in $u,v$ has zero or $r$ solutions. Otherwise complete the squares to obtain $u'^2-av'^2=t$. The left side is the norm of $u'+v'\sqrt a$ from the field with $r^2$ elements to the integers modulo $r$. It vanishes only at zero. Every $t\ne0$ is attained, since the sets of values of $u'^2$ and $t+av'^2$ each have $(r+1)/2$ elements and hence meet. The norm is multiplicative, so each $t\ne0$ is attained equally often, namely $(r^2-1)/(r-1)=r+1$ times.

The row sums now force the counts in \eqref{eq:twovalues}. The sum of squares in each row is $b/p$. Thus $\operatorname{tr}((B^\top B)^2)=b^2/p$ and $\operatorname{tr}(B^\top B)=b$, which imply $B^\top B=(b/p)I_p$ by equality in Cauchy--Schwarz.

\subsection{Initializing a local search}\label{sec:direct}

These designs are also good starting points for a numerical search. For $d\in\{16,32,64\}$ and $n/d=1.5,1.75,\ldots,3$ we ran a quasi-Newton method (L-BFGS) with equal weights and at most $500$ steps. We started it from the designs of the supplementary code and from ten independent Gaussian draws per setting, and compared the results with the smallest $R$ found by any run. Our designs came within $0.01\%$ of this value in all $21$ settings, after a median of at most five steps. In four of the settings they are random, and there $39$ of $40$ runs succeeded. From random draws only $44$ of $210$ runs did so, with medians between $63$ and $317$ steps, and $108$ runs used all $500$ steps. We had used the same settings to choose the additional groups in the code, so this comparison is exploratory.

\proofsection{Principal subspaces at a local minimum}{Theorem}{thm:span}\label{sec:span}

We show that the affine hull of the positive-weight points is a principal subspace. Stationarity will force the hull to pass through zero and split along eigenspaces. A rotation will then rule out skipping a larger eigenvalue. We use the ordering of the gradient in Lemma~\ref{lem:field} and the following linear algebra fact, which separates the axes.

\begin{lem}[Kernels of a decreasing family]\label{lem:kernels}
Let $M_1,\ldots,M_K$ be real symmetric matrices of the same size such that $M_k-M_{k-1}$ is negative definite for $2\le k\le K$. Then the sum $\ker M_1+\cdots+\ker M_K$ is direct, and $v^\top M_Kv\le0$ for every $v$ in this sum.
\end{lem}

\begin{proof}
Induct on $K$, starting with a single kernel. On the sum $N$ of the first $K-1$ kernels, $M_{K-1}$ is nonpositive by induction. Thus $M_K$ is negative definite on $N$ and $N\cap\ker M_K=\{0\}$. Adding any vector in $\ker M_K$ leaves the quadratic form unchanged.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:span}]
Discard points of zero weight. To differentiate the pairwise distances, we first rule out coincidences. If the first two points coincide at $x$, move them to $x+\varepsilon w_2u$ and $x-\varepsilon w_1u$ for a unit vector $u$. Their weighted first-order changes cancel for $V$ and for distances to points away from $x$. Distances to other points at $x$ can only increase. Thus the change in $J$ is at most $-2w_1w_2(w_1+w_2)\varepsilon+o(\varepsilon)<0$ for small $\varepsilon>0$, a contradiction.

The points are therefore distinct. Stack them as rows of $X$ and write $v_j$ for column $j$. Differentiating \eqref{eq:cost} and applying \eqref{eq:order} gives
\[
 M(\lambda_j)v_j=0,\qquad
 (M(s)v)_i=w_i a_{x_i}(s)v_i-\sum_{\ell\ne i}\frac{w_iw_\ell(v_i-v_\ell)}{\norm{x_i-x_\ell}} .
\]
Only the diagonal of this symmetric matrix depends on $s$, and each diagonal entry decreases strictly. For the distinct eigenvalues $s_1<\cdots<s_K=1$, group the columns with $\lambda_j=s_k$ into a block with column space $W_k\subseteq\ker M(s_k)$. By Lemma~\ref{lem:kernels}, the column space $W$ of $X$ satisfies
\[
 \dim W=\sum_{k=1}^K\dim W_k,\qquad v^\top M(1)v\le0\quad\text{for every }v\in W .
\]

Since $\one^\top M(1)\one=\sum_iw_i a_{x_i}(1)>0$, the vector $\one$ lies outside $W$. Its projection $z$ onto $W^\perp$ satisfies $X^\top z=0$ and $\one^\top z=\norm z^2>0$. Dividing by $\norm z^2$ gives affine coefficients for the origin. The affine hull therefore equals the row space $S$ of $X$.

Let $S_k$ be the projection of $S$ onto the eigenspace of $s_k$. Each column block has equal row and column ranks, so
\[
 S\subseteq\bigoplus_k S_k,\qquad
 \sum_k\dim S_k=\sum_k\dim W_k=\operatorname{rank}X=\dim S .
\]
Hence $S=\bigoplus_k S_k$. If $S$ were not principal, there would be unit eigenvectors in $S^\perp$ and $S$ with eigenvalues $s>t$, respectively. Rotate each point $x$ to $y$ in their plane, sending $(0,\beta)$ to $(\beta\sin\phi,\beta\cos\phi)$. Then
\[
 b_y(v)-b_x(v)=\beta^2\sin^2\phi\left(\frac1{v+s}-\frac1{v+t}\right).
\]
For small $\phi>0$ this is nonpositive and is strictly negative for at least one point since the points span $S$. The rotation preserves all pairwise distances, so Lemma~\ref{lem:field}(i) implies that $J$ decreases. This contradicts local optimality.
\end{proof}

\proofsection{The cost of unequal eigenvalues}{Theorem}{thm:near}\label{sec:near}

\subsection{A computable bound}

For a regular simplex on the first $n-1$ principal axes, we seek an upper bound on $J(Q)-J_0$ in terms of the effective rank $\tau$. We first bound the contribution of each eigenvalue. Let $f$ be the density of $Y_1$, and for $s>0$ put
\begin{equation}\label{eq:A}
 A(s)=\int_0^\infty f\!\left(\frac{\ropt}{\sqrt{1+v}}\right)\frac{p(v)}{v+s}\,\frac{\mathrm dv}{\sqrt v} .
\end{equation}

\begin{prop}[Computable bound]\label{prop:near}
Let $Y$ be as in Theorem~\ref{thm:simp}, with $d\ge3$ for the sphere, and let $2\le n\le d+1$ and $\lambda_{n-1}>0$. Then every centered regular simplex $Q$ of radius $\ropt$ in the span of the first $n-1$ principal directions, with equal weights, satisfies
\begin{equation}\label{eq:near}
 0\le J(Q)-\min J\le J(Q)-J_0\le\frac{\ropt^2}{n-1}\sum_{j=2}^{n-1}\bigl[A(\lambda_j)-A(1)\bigr],
\end{equation}
where the minimum is over all designs with at most $n$ points.
\end{prop}

\begin{proof}
The first inequality is immediate, and the second holds since $J\ge J_0$ by \eqref{eq:lower}. For the third, we use that $H$ is convex and hence lies above its tangent lines. For the distributions considered here $f$ is nonincreasing on $[0,\infty)$. The substitution $u=t^2$ gives
\[
 H(q)=2\int_{\sqrt q}^\infty tf(t)\dd t=\int_q^\infty f(\sqrt u)\dd u ,
\]
so the slope $-f(\sqrt q)$ of $H$ is nondecreasing in $q$. Therefore
\begin{equation}\label{eq:convex}
 H(q_0)-H(q)\le f(\sqrt{q_0})\,(q-q_0)\qquad(q,q_0\ge0) .
\end{equation}

Let $x$ lie in the span of the first $n-1$ directions with $\norm x=\ropt$. We apply \eqref{eq:convex} with $q=b_x(v)$ and $q_0=\ropt^2/(1+v)$, which is the value of $b$ at $\ropt e_1$. Since $\ropt^2=\sum_{j=1}^{n-1}x_j^2$,
\[
 q-q_0=\sum_{j=1}^{n-1}x_j^2\left(\frac1{v+\lambda_j}-\frac1{v+1}\right) .
\]
Subtracting \eqref{eq:rep} at $\ropt e_1$ from \eqref{eq:rep} at $x$, we obtain
\begin{align*}
 V(x)-g(\ropt)
 &=\frac12\int_0^\infty p(v)\,[H(q_0)-H(q)]\frac{\mathrm dv}{\sqrt v}\\
 &\le\frac12\sum_{j=1}^{n-1}x_j^2\int_0^\infty p(v)f\!\left(\frac{\ropt}{\sqrt{1+v}}\right)\left(\frac1{v+\lambda_j}-\frac1{v+1}\right)\frac{\mathrm dv}{\sqrt v}\\
 &=\frac12\sum_{j=2}^{n-1}[A(\lambda_j)-A(1)]\,x_j^2 .
\end{align*}
The term $j=1$ vanishes because $\lambda_1=1$.

By simplex symmetry, $\sum_i x_ix_i^\top$ is a multiple of the identity on the span of the vertices. Taking traces gives $\sum_i x_{ij}^2=n\ropt^2/(n-1)$ for $j\le n-1$. The pairwise term $2\rho_n\ropt$ cancels in $J(Q)-J_0$, so
\[
 J(Q)-J_0=\frac2n\sum_{i=1}^n[V(x_i)-g(\ropt)]
 \le\sum_{j=2}^{n-1}[A(\lambda_j)-A(1)]\,\frac1n\sum_{i=1}^nx_{ij}^2
 =\frac{\ropt^2}{n-1}\sum_{j=2}^{n-1}[A(\lambda_j)-A(1)].\qedhere
\]
\end{proof}

\subsection{Proof of the theorem}

\begin{proof}[Proof of Theorem~\ref{thm:near}]
The lower bound $J\ge J_0$ follows from \eqref{eq:lower}. Since $\lambda_1=1$, the effective rank is $\tau=\sum_j\lambda_j>1$. To prove \eqref{eq:order-near}, we need
\[
 (\tau-1)[J(Q)-J_0]\le c_Y\,\E\norm{Z-Z'}.
\]
We compare the two sides through a common integral. Write $c_f=\sup_{x\ge0}x^2f(x)$. Concavity gives $\log(1+\lambda s)\ge\lambda\log(1+s)$ for $0\le\lambda\le1$, so
\[
 \prod_j(1+\lambda_j s)\ge(1+s)^\tau,\qquad
 I_\tau=\int_0^\infty s^{-1/2}(1+s)^{-\tau/2}\dd s<\infty .
\]
For $0<t\le1$ substitute $s=1/v$ in \eqref{eq:A} and write $x=\ropt\sqrt{s/(1+s)}$. Then
\[
 \ropt^2[A(t)-A(1)]
 =\int_0^\infty\frac{1-t}{1+ts}\,x^2 f(x)
       \prod_j(1+\lambda_j s)^{-1/2}\frac{\dd s}{\sqrt s}
 \le c_f I_\tau .
\]
Averaging in \eqref{eq:near} gives $J(Q)-J_0\le c_f I_\tau$.

For a standard Gaussian vector $G$, the Laplace transform of $\norm{\Sigma^{1/2}G}^2$ gives the same product. Apply \eqref{eq:root} and integrate by parts,
\[
\begin{aligned}
 \sqrt{2\pi}\,\E\norm{\Sigma^{1/2}G}
 &\ge\int_0^\infty[1-(1+s)^{-\tau/2}]\,s^{-3/2}\dd s\\
 &=\tau\int_0^\infty s^{-1/2}(1+s)^{-\tau/2-1}\dd s=(\tau-1)I_\tau .
\end{aligned}
\]
For the last equality integrate the derivative of $2\sqrt s(1+s)^{-\tau/2}$ between its zero limits. Projecting $Z-Z'$ onto $G$ as in Appendix~\ref{sec:field} gives
\[
 \E\norm{Z-Z'}=\sqrt{\frac\pi2}\,\E\norm{\Sigma^{1/2}G}\,\E|Y_1-Y_1'| .
\]
Cancelling $I_\tau$ yields
\begin{equation}\label{eq:law-ratio}
 \frac{J(Q)-J_0}{\E\norm{Z-Z'}}\le\frac{2c_f}{\E|Y_1-Y_1'|}\cdot\frac1{\tau-1} .
\end{equation}
If $Y$ is Gaussian, then $x^2f(x)$ is largest at $x^2=2$, which gives $c_f=\sqrt{2/\pi}/e$. Moreover, $\E|Y_1-Y_1'|=2/\sqrt\pi$. The first factor in \eqref{eq:law-ratio} is therefore $\sqrt2/e$.

In the other cases $f$ is nonincreasing on $[0,\infty)$, and we show that $\E|Y_1-Y_1'|\ge\frac43x^2f(x)$ for every $x\ge0$ with $f(x)>0$. The first factor in \eqref{eq:law-ratio} is then at most $3/2$. Since $Y_1$ and $Y_1'$ are independent and symmetric, their signs are random and independent of their absolute values. For real numbers $a$ and $b$, the mean of $|a+b|$ and $|a-b|$ is $\max(|a|,|b|)$. With $F(t)=\Pr(|Y_1|\le t)$ we obtain
\[
 \E|Y_1-Y_1'|=\E\max(|Y_1|,|Y_1'|)=\int_0^\infty\bigl(1-F(t)^2\bigr)\dd t .
\]
The slope $2f$ of $F$ is nonincreasing, so $F$ is concave and lies below its tangent line at $x$. This line is $\ell(t)=F(x)+m(t-x)$ with slope $m=2f(x)$. Put $\ell_0=\ell(0)=F(x)-mx$, which is nonnegative because $F(0)=0$. Let $t_1$ be the point at which $\ell$ reaches one. For $0\le t\le t_1$ we have $0\le F(t)\le\ell(t)\le1$, and the substitution $y=\ell(t)$ gives
\[
 \int_0^\infty\bigl(1-F(t)^2\bigr)\dd t\ge\int_0^{t_1}\bigl(1-\ell(t)^2\bigr)\dd t
 =\frac1m\int_{\ell_0}^1(1-y^2)\dd y
 =\frac{(1-\ell_0)^2(2+\ell_0)}{3m}\ge\frac{2(1-\ell_0)^2}{3m} .
\]
Finally, $mx=F(x)-\ell_0\le1-\ell_0$. The last expression is therefore at least $\frac23mx^2=\frac43x^2f(x)$. This proves \eqref{eq:order-near} with $c_Y=3/2$.
\end{proof}

\subsection{Another family of distributions}

The proofs of Theorems~\ref{thm:simp} and~\ref{thm:near} use only a few properties of the distribution of one coordinate $Y_1$. They therefore extend to the following family, which contains the uniform distributions on the ball and the sphere.

\begin{cor}[Spherically symmetric distributions with beta marginals]\label{cor:beta}
Suppose $Y$ is spherically symmetric and $Y_1$ has density proportional to $(1-t^2)^{(D-3)/2}\one\{|t|<1\}$ for some real $D\ge3$. Then Theorems~\ref{thm:simp} and~\ref{thm:near} apply with the same conditions on $n$ and $\Sigma$ and with $c_Y=3/2$.
\end{cor}

\begin{proof}
In Appendix~\ref{sec:axis} the marginal gives the same kernel $(1+h^2u^2)^{-D/2}$ as for the ball. The proof uses only $D\ge3$, and Appendix~\ref{sec:near} uses only that the density is nonincreasing on $[0,\infty)$.
\end{proof}

For integer $D\ge\max(d,3)$, projecting the uniform distribution on the unit sphere in $\R^D$ onto any $d$ coordinates preserves this marginal. Taking $D=d+2$ gives the uniform ball.

\section{Random samples and estimated parameters}\label{sec:further}
\InsertMark{proof}{Random samples and estimated parameters\hfill}

\subsection{Comparison with random draws}\label{sec:half}

We center and shrink an independent Gaussian sample. The scale is chosen so that the difference between two adjusted points has the same distribution as the difference between an adjusted point and a fresh draw. This makes both distance terms in $J$ explicit.

\begin{thm}[Comparison with random draws]\label{thm:half}
Let $P$ be a Gaussian distribution on $\R^d$ with mean $\mu$ and covariance matrix $\Sigma\ne0$, let $n\ge1$, and put
\[
 \eta_n=\frac1{1+\sqrt{1+1/n}}<\frac12 .
\]
\textup{(i)} Let $Z_1,\ldots,Z_n$ be independent draws from $P$ with sample mean $\bar Z$. The design $\hat Q$ with weight $1/n$ at each of the points
\begin{equation}\label{eq:shrunk}
 X_i=\mu+\sqrt{\frac n{n+1}}\,(Z_i-\bar Z)
\end{equation}
satisfies $\E R(\hat Q)=\eta_n$. Hence $\min_QR(Q)\le\eta_n$, with strict inequality if $n\ge2$.

\textup{(ii)} With $\tau=\operatorname{tr}\Sigma/\lambda_{\max}(\Sigma)$, every design $Q$ with at most $n$ points satisfies
\[
 R(Q)\ge\eta_n-\frac{2n}{3\tau}.
\]
\end{thm}

As $n/\tau\to0$, the adjusted sample is asymptotically optimal in expectation.

\begin{proof}
\textup{(i)} Center the target at zero. To show that $\E R(\hat Q)=\eta_n$, we compare the two types of differences in the energy distance. For independent fresh draws $Z,Z'$ and $i\ne j$,
\[
 \operatorname{Cov}(X_i)=\frac{n-1}{n+1}\Sigma,\qquad
 Z-X_i\ \overset{\rm law}=\ X_i-X_j\ \overset{\rm law}=
 \sqrt{\frac n{n+1}}\,(Z-Z').
\]
Indeed both differences are centered Gaussian with covariance $2n\Sigma/(n+1)$. The diagonal terms vanish, so
\[
 \E R(\hat Q)=n\left[\left(2-\frac{n-1}n\right)\sqrt{\frac n{n+1}}-1\right]=\eta_n.
\]
For $n\ge2$, Jensen's inequality and the triangle inequality give
$J(\hat Q)\ge 2\sum_i\norm{X_i}/n^2$.
Since $X_1$ has nonzero Gaussian covariance, the right side exceeds every fixed threshold with positive probability. Thus some realization scores strictly below the mean.

\textup{(ii)} We show that every design satisfies $R(Q)\ge\eta_n-2n/(3\tau)$. Center the Gaussian at zero and scale it so that $\lambda_1=1$. Then $\tau=\sum_j\lambda_j$ and $\E\norm{Z-Z'}=\sqrt2 M$ with $M=\E\norm Z$. For $n=1$, symmetry and convexity give $J(Q)\ge2V(0)=2M$, hence $R(Q)\ge\sqrt2-1=\eta_1$. For $n\ge2$, we bound $g(r)$ by averaging over the sign of $Z_1$.

Write $a=r^2+\norm Z^2$, $b=2rZ_1$ and $\kappa=1-1/\sqrt2$. The concave function $\sqrt{2+2\sqrt{1-y}}$ lies above its chord $2-2\kappa y$ on $[0,1]$. Taking $y=b^2/a^2$ gives
\begin{equation}\label{eq:gbound}
\begin{aligned}
 g(r)&=\tfrac12\E\left(\sqrt{a+b}+\sqrt{a-b}\right)
 \ge\E\sqrt a-\kappa\,\E\frac{b^2}{a^{3/2}}\\
 &\ge\rho_n r+\sqrt{1-\rho_n^2}\,M
 -\frac{8\kappa}{3\sqrt3}\,\E\frac{Z_1^2}{\norm Z}.
\end{aligned}
\end{equation}
The last line uses Cauchy--Schwarz and the maximum of $r^2/(r^2+w^2)^{3/2}$ at $r^2=2w^2$.

To bound the error, write $Z_j=\sqrt{\lambda_j}Y_j$. For $\lambda_j>0$ exchange $Y_1,Y_j$ to obtain $\tilde Z$. Since $\norm{\tilde Z}^2-\norm Z^2=(1-\lambda_j)(Y_j^2-Y_1^2)$, exchangeability gives
\[
 2\E\frac{Y_j^2-Y_1^2}{\norm Z}
 =\E\left[(Y_j^2-Y_1^2)\left(\frac1{\norm Z}-\frac1{\norm{\tilde Z}}\right)\right]\ge0.
\]
Multiplying by $\lambda_j$ and summing gives
\[
 \tau\,\E\frac{Z_1^2}{\norm Z}\le M .
\]
At $r=\ropt$ the linear term in \eqref{eq:gbound} cancels in $J_0$. Hence
\[
 \frac{J(Q)}{\sqrt2 M}\ge\frac{J_0}{\sqrt2 M}
 \ge\sqrt{1+\frac1n}-\frac{8(\sqrt2-1)}{3\sqrt3\,\tau}.
\]
Since $R(Q)=n[J(Q)/(\sqrt2 M)-1]$, the result follows from $n(\sqrt{1+1/n}-1)=\eta_n$ and $8(\sqrt2-1)/(3\sqrt3)<2/3$.
\end{proof}

\subsection{Random rotations}

By Theorem~\ref{thm:half}(i), the value $\eta_n$ is attained on average for every covariance matrix. A rotation argument explains why this comparison is independent of the spectrum.

\begin{prop}[Dependence on the scatter matrix]\label{prop:iso}
Let $Y$ be spherically symmetric in $\R^d$ with finite first moment and $\Pr(Y\ne0)>0$. Let $\Sigma\ne0$ be positive semidefinite. For a design $Q$ with locations $x_i$ and an independent, uniformly distributed orthogonal matrix $O$, let $Q_\Sigma$ have the locations $\Sigma^{1/2}Ox_i$ and the same weights. If $P_\Sigma$ is the distribution of $\Sigma^{1/2}Y$, then
\[
 \frac{\E\energy(Q_\Sigma,P_\Sigma)}{\E\norm{\Sigma^{1/2}(Y-Y')}}=\frac{\energy(Q,P_I)}{\E\norm{Y-Y'}} .
\]
In particular, the minimum of $R$ over designs with at most $n$ points is never larger for $\Sigma$ than for the identity matrix.
\end{prop}

\begin{proof}
Let $U$ be uniform on the unit sphere and put $c=\E\norm{\Sigma^{1/2}U}>0$. A vector $W$ with a rotation-invariant distribution has the form $W=\norm W\,U$ with $U$ independent of $\norm W$, and hence $\E\norm{\Sigma^{1/2}W}=c\,\E\norm W$. The vectors $Ox_i-Y$, $O(x_i-x_j)$ and $Y-Y'$ all have rotation-invariant distributions, and the norm of $Ox_i-Y$ has the distribution of $\norm{x_i-Y}$. Every mean distance in the energy distance is therefore multiplied by the same factor $c$. For the last claim, let $Q$ be optimal for the identity matrix. Some realization of $Q_\Sigma$ is at least as good as the mean.
\end{proof}

\begin{cor}[Orthogonal projections]\label{cor:projection}
For any spherically symmetric target as in Proposition~\ref{prop:iso} and any $n$, orthogonal projection onto a nonzero subspace cannot increase the minimum relative energy distance. This holds for prescribed or optimized weights.
\end{cor}

\begin{proof}
Take $\Sigma$ to be the projection matrix in Proposition~\ref{prop:iso}. Applied to an optimal design, the proposition guarantees that some orthogonal transformation followed by projection preserves the weights without increasing the relative energy distance.
\end{proof}

\subsection{Estimated parameters}\label{sec:plugin}

We now drop the normalization of Section~\ref{sec:results} and let $P$ be the distribution of $Z=\mu+\Sigma^{1/2}Y$ with $\Sigma\ne0$. In practice $\mu$ and $\Sigma$ are unknown and are replaced by estimates $\hat\mu$ and $\hat\Sigma$. When $Y$ is Gaussian, these can be the sample mean and covariance matrix. Let $\hat P$ be the distribution of $\hat Z=\hat\mu+\hat\Sigma^{1/2}Y$, conditionally on the estimates. When $\hat P$ satisfies the assumptions of Theorem~\ref{thm:span}, we can search for the positive-weight points in the first $\min(d,n-1)$ sample principal directions, relative to $\hat\mu$. The search uses all sample eigenvalues. For Gaussian $Y$ the theorem allows a singular, nonzero $\hat\Sigma$, as occurs when there are fewer observations than dimensions.

To compare designs under two target laws, let $F_{P,u}(t)=\Pr_{Z\sim P}(u^\top Z\le t)$ and let $U$ be uniform on the unit sphere. Apply \eqref{eq:cdf} to the projections and use $\E|U^\top x|=\E|U_1|\,\norm x$ in \eqref{eq:energy}. With our normalization this gives the half-space identity of \citet[Theorem~4]{gerber2025DensityEstimationUsing},
\[
 \E_U\int_{\R}\bigl[F_{P,U}(t)-F_{Q,U}(t)\bigr]^2\dd t
 =\tfrac12\,\E|U_1|\,\energy(Q,P).
\]
Thus $\energy^{1/2}$ obeys the triangle inequality, which controls the cost of replacing $P$ by $\hat P$.

\begin{prop}[Estimated parameters]\label{prop:plugin}
\textup{(i)} Let $P$ and $\hat P$ have finite mean, and consider either all designs with at most $n$ points or only those with equal weights. If the energy distance of a design $\hat Q$ satisfies $\energy(\hat Q,\hat P)^{1/2}\le\min_Q\energy(Q,\hat P)^{1/2}+\delta$ for some $\delta\ge0$, then
\[
 \energy(\hat Q,P)^{1/2}\le\min_Q\energy(Q,P)^{1/2}+2\,\energy(\hat P,P)^{1/2}+\delta .
\]

\textup{(ii)} Let $Y$ be Gaussian and let $\hat\mu$ and $\hat\Sigma$ be the sample mean and covariance matrix, with divisor $N-1$, of $N\ge2$ independent observations from $P$. Then, for every $d$, $\mu$ and $\Sigma$,
\begin{equation}\label{eq:sampling}
 \E\energy(\hat P,P)\le\frac{\E\norm{Z-Z'}}N .
\end{equation}
\end{prop}

\begin{proof}
\textup{(i)} Let $Q^*$ be optimal for $P$ and $\hat Q$ optimal up to $\delta$ in $\energy^{1/2}$ for $\hat P$. Each change of target costs at most $\energy(\hat P,P)^{1/2}$ by the triangle inequality. Thus
\begin{align*}
 \energy(\hat Q,P)^{1/2}&\le\energy(\hat Q,\hat P)^{1/2}+\energy(\hat P,P)^{1/2}\\
 &\le\energy(Q^*,\hat P)^{1/2}+\delta+\energy(\hat P,P)^{1/2}\\
 &\le\energy(Q^*,P)^{1/2}+2\,\energy(\hat P,P)^{1/2}+\delta .
\end{align*}

\textup{(ii)} We need $\E\energy(\hat P,P)\le\E\norm{Z-Z'}/N$. If $\Sigma=0$, both sides vanish. Otherwise project onto an independent standard Gaussian vector $G$ as in Appendix~\ref{sec:field}. Given $G$, write $\sigma_G^2=G^\top\Sigma G$ and $\nu=N-1$. The projected sample mean and variance are independent, with
\[
 G^\top(\hat\mu-\mu)\sim N(0,\sigma_G^2/N),\qquad
 G^\top\hat\Sigma G=\sigma_G^2\xi,\qquad \nu\xi\sim\chi_\nu^2 .
\]
Conditional on $G,\xi$, the projections of $Z-\hat Z$, $Z-Z'$ and $\hat Z-\hat Z'$ are centered normal with variances
$\sigma_G^2(1+1/N+\xi)$, $2\sigma_G^2$ and $2\sigma_G^2\xi$, respectively. Taking mean absolute values and cancelling the common factor $\E\sigma_G$ gives
\[
 \frac{\E\energy(\hat P,P)}{\E\norm{Z-Z'}}=\sqrt2\,\E\sqrt{1+1/N+\xi}-1-\E\sqrt\xi .
\]

Since $\E\xi=1$, Jensen's inequality bounds the first term by $\sqrt{2(2+1/N)}\le2+1/(2N)$. It remains to prove $\E\sqrt\xi\ge1-1/(2N)$.

Let $\gamma_k=\sqrt2\,\Gamma((k+1)/2)/\Gamma(k/2)$ be the mean length of a standard normal vector in $\R^k$. Using $\gamma_k\gamma_{k+1}=k$ and $\gamma_k\le\sqrt k$ gives
\[
 \E\sqrt\xi=\frac{\gamma_\nu}{\sqrt\nu}
 =\frac{\sqrt\nu\,(\nu+2)}{(\nu+1)\gamma_{\nu+3}}
 \ge\frac{\sqrt\nu\,(\nu+2)}{(\nu+1)\sqrt{\nu+3}} .
\]
This last expression is at least $(2\nu+1)/(2(\nu+1))=1-1/(2N)$. Indeed, squaring both sides and clearing denominators reduces the comparison to
\[
 4\nu(\nu+2)^2-(2\nu+1)^2(\nu+3)=3(\nu-1)\ge0 .\qedhere
\]
\end{proof}

To interpret this result, we use the relative energy distance $R$ from \eqref{eq:relative-def}. If $\hat Q$ minimizes $\energy(Q,\hat P)$, then Proposition~\ref{prop:plugin} and Minkowski's inequality give
\begin{equation}\label{eq:relative}
 \{\E R(\hat Q)\}^{1/2}\le\min_QR(Q)^{1/2}+2\sqrt{n/N} .
\end{equation}
The effect of estimation is thus small as soon as $N$ is large compared with $n$, for every dimension and every covariance matrix.

\end{document}